\documentclass[11pt,oneside]{amsart}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\DeclareTextSymbolDefault{\textsection}{OMS}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{array,enumitem}
\usepackage[svgnames]{xcolor}
\usepackage{xurl}
\usepackage[unicode,colorlinks,allcolors=Navy,breaklinks=true,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\usepackage{orcidlink}
\hypersetup{pdftitle={The non-tempered Gan-Gross-Prasad conjecture for real unitary groups: the Fourier-Jacobi case},
 pdfauthor={Xiang Fan},
 pdfsubject={Representation theory of real unitary groups},
 pdfkeywords={Non-tempered Gan-Gross-Prasad conjecture, real unitary groups, Fourier-Jacobi models, Langlands packets of Arthur type, theta correspondence}}
\setlist{topsep=.45em,itemsep=.25em,parsep=.15em}
\setlist[enumerate,1]{leftmargin=2.1em,label=\textup{(\roman*)},ref=\roman*}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title[The non-tempered Gan--Gross--Prasad conjecture]{The non-tempered Gan--Gross--Prasad conjecture\\for real unitary groups: the Fourier--Jacobi case}
\author[Xiang Fan]{Xiang Fan\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{\href{mailto:fanx8@mail.sysu.edu.cn}{fanx8@mail.sysu.edu.cn}}
\date{}

\begin{document}
\begin{abstract}
We establish the Fourier--Jacobi analogue of the non-tempered local
Gan--Gross--Prasad conjecture (Gan, Gross and Prasad, 2020) for real
unitary groups in every even codimension. For Langlands packets associated
with arbitrary Arthur parameters, the total multiplicity over relevant
pure inner forms is zero or one. We characterize nonvanishing by a
corrected relevance criterion: after duality and a character twist,
two exceptional configurations of length-three blocks are allowed in
addition to ordinary matching. The Gan--Gross--Prasad root-number
formula identifies the unique distinguished pair when it exists.
We prove a transfer theorem expressing the Fourier--Jacobi multiplicity
for any two irreducible unitarizable representations of the same real
unitary group as a product of two codimension-one Bessel multiplicities
of suitable theta lifts. Together with our companion Bessel
classification this proves the criterion.
Independently of that classification, we construct counterexamples to
ordinary matching on quasi-split groups in every even codimension and
arbitrarily large rank, with both associated Langlands parameters
non-tempered and of regular infinitesimal character.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}
\subsection{The non-tempered Gan--Gross--Prasad conjecture}
The local Gan--Gross--Prasad conjecture predicts the multiplicities of periods in generic Langlands packets \cite[Sections 9--10 and Conjecture 17.3]{GGP}\cite[Section 1.1]{XueFJ}. In 2020, Gan, Gross and Prasad proposed an extension to Langlands packets associated with Arthur parameters in the Bessel setting \cite[Section 12]{GGP}\cite[Sections 1--2 and Conjecture 6.1]{GGP20}, and called for an analogous conjecture for Fourier--Jacobi models (\cite[Sections 1.2 and 2.1--2.2]{XueFJ}), leaving its precise formulation to the reader \cite[p.~2302]{GGP20}. We establish the Fourier--Jacobi analogue in every even codimension for real unitary groups, the complex-linear isometry groups of nondegenerate Hermitian forms. We work with the associated Langlands packets, not with the full Arthur packets \cite[Section 1]{ArancibiaMezo} considered in \cite[Conjecture 7.1]{GGP20}.

Gan and Ichino deduced the Fourier--Jacobi conjecture for non-Archimedean unitary groups from the Bessel case \cite{GanIchino}. Xue proved the conjecture for generic packets of real unitary groups \cite[Section 1.1 and Theorem 1.1]{XueFJ}. For the analogous non-tempered problem over non-Archimedean fields, see \cite[Theorems 4.1 and 4.4]{Haan} for particular packets of \(\operatorname U(3)\times\operatorname U(3)\) and \cite[Theorem 1.2 and Remark 1.3]{CCW} for Bessel periods. Our companion paper replaces the ordinary matching condition of \cite[Section 3]{GGP20} in the real Bessel case by a criterion allowing two exceptional configurations of Arthur blocks of length three \cite[Section 1.1 and Theorem 1.1]{FanBessel}. Theorem~\ref{thm:classification} gives the corresponding Fourier--Jacobi classification, including its root-number labels \cite[Section 5]{GGP}. Corollary~\ref{cor:examples} shows directly that ordinary matching is not necessary, even for two non-tempered associated Langlands parameters (with unbounded dual Weil image).

The main new ingredient in passing from Bessel to Fourier--Jacobi periods is Theorem~\ref{thm:transfer}. Independently of the Bessel classification, it expresses the Fourier--Jacobi multiplicity of two irreducible \emph{unitarizable} representations (admitting continuous positive-definite invariant Hermitian forms) of the same real unitary group as a product of two codimension-one Bessel multiplicities. Outside the generic case the difficulty is descent from a pair of standard modules (normalized inductions with ordered positive real exponents from unitary data satisfying the matrix-coefficient bounds in \cite[Section 1.4]{XueFJ}) to their \emph{Langlands quotients}, the unique irreducible quotients \cite[Theorem 6.1 and (15.1d)--(15.1f)]{AdamsVogan}. The inducing data and normalization are recalled in Section~\ref{sec:standard}. We overcome this difficulty by controlling the full theta lifts back to the original groups, in the convention of \cite[Section 2.2]{Ichino}, and using uniqueness on the pair of standard modules.

\subsection{Classification of Fourier--Jacobi periods}\label{sec:classintro}
Let \(V\) and \(W\) be finite-dimensional complex spaces with nondegenerate skew-Hermitian forms (linear in the first variable, conjugate-linear in the second, and satisfying \(q(y,x)=-\overline{q(x,y)}\)). A \emph{hyperbolic plane} is a nondegenerate two-dimensional space containing a nonzero \emph{isotropic vector}, that is, a vector \(v\ne0\) with \(q(v,v)=0\). Assume
\[
 V=W\mathbin{\perp} Z,\qquad Z\text{ an orthogonal sum of }r\text{ hyperbolic planes}.
\]
Fix the additive character \(\psi(x):=\exp(-2\pi i x)\) of \(\mathbb R\). For a continuous homomorphism \(\alpha:\mathbb C^\times\to\mathbb C^\times\) (a \emph{quasi-character}), put \(\alpha^c(z):=\alpha(\bar z)\). A quasi-character of absolute value one is a \emph{unitary character}. A unitary character is \emph{conjugate-self-dual} if \(\alpha^c=\alpha^{-1}\), with sign \(\alpha(-1)\). Fix such a character \(\mu\) of sign \(-1\). Write \(q_V\) for the form on \(V\) and \(\operatorname U(V)\) for its group of complex-linear isometries, and similarly for \(W\). Use the \emph{Fourier--Jacobi subgroup} \(S_V\) and its representation \(\nu_{\psi,\mu}\) of \cite[Sections 1.2 and 2.1--2.2]{XueFJ}, with the precise flag, character and splitting conventions in Section~\ref{sec:models}. In equal dimension, \(S_V=\operatorname U(W)\) and \(\nu_{\psi,\mu}\) is the smooth Weil representation restricted to this group. Representations are in the Casselman--Wallach category of \cite[Section 1.4]{XueFJ}; Hom spaces are continuous equivariant maps, \(\widehat\otimes\) is the \emph{completed projective tensor product} (the completion for the finest locally convex tensor topology making the canonical bilinear map jointly continuous; \cite[Appendix A, p.~187]{CasselmanHechtMilicic}), and the overline denotes complex conjugation.

For Casselman--Wallach representations \(\pi\) and \(\sigma\) of \(\operatorname{U}(V)\) and \(\operatorname{U}(W)\), respectively, define
\[
 m(\pi,\sigma):=\dim\operatorname{Hom}_{S_V}
 \bigl(\pi\widehat{\otimes}\sigma\widehat{\otimes}
 \overline{\nu_{\psi,\mu}},\mathbb C\bigr).
\]
A \emph{Fourier--Jacobi period} is a nonzero element of the Hom space defining the multiplicity.

To state the classification, write
\[
 \nu(z):=z\bar z,\qquad
 \chi_x(z):=(z/|z|)^{2\operatorname{Re}x}\nu(z)^{i\operatorname{Im}x},
 \qquad x\in\tfrac12\mathbb Z+i\mathbb R.
\]
All complex powers of \(\nu(z)>0\) use the real logarithm. We describe Langlands parameters on the complex Weil group \(W_{\mathbb C}=\mathbb C^\times\), and Arthur parameters on \(W_{\mathbb C}\times\operatorname{SL}_2(\mathbb C)\). For a representation \(\varphi\) of either group, let \(g^c\) denote conjugation of the Weil-group coordinate, leaving the \(\operatorname{SL}_2\)-coordinate unchanged. A \emph{conjugate-self-dual representation of sign} \(b\in\{1,-1\}\) is one admitting a nondegenerate complex bilinear form \(B\) with \(B(\varphi(g)v,\varphi(g^c)w)=B(v,w)\) and \(B(w,v)=b B(v,\varphi(-1)w)\), where \(-1\) denotes the Weil-group element (with trivial second coordinate if present); see \cite[Section 3, pp.~10--12]{GGP}. For a conjugate-self-dual character this sign is its value at \(-1\). For unitary groups of dimension \(n\) we use sign \((-1)^{n-1}\) \cite[Section 5.1]{Ichino}. Concretely, a \emph{Langlands parameter} in dimension \(n\) is an \(n\)-dimensional sum of quasi-characters: conjugate-self-dual characters \(\chi_x\) with \(2x\in n-1+2\mathbb Z\) are unrestricted, and the remaining constituents occur in pairs \(\alpha\oplus(\alpha^c)^{-1}\), where \(\alpha^c(z)=\alpha(\bar z)\) \cite[(1.1)]{XueFJ}. For an \emph{Arthur parameter}, retain also the algebraic \(\operatorname{SL}_2(\mathbb C)\)-factor and require bounded image on \(W_{\mathbb C}\). Following \cite[(2-1)--(2-4), Definition 2.1 and Remark 2.2]{MoeglinRenard} and \cite[Section 1.1]{FanBessel}, write an \emph{Arthur block} as \([x,j]:=\chi_x\boxtimes\operatorname{Sym}^{j-1}(\mathbb C^2)\), \(j\geqslant1\), the outer tensor product with the \((j-1)\)-st symmetric power of the defining \(\operatorname{SL}_2\)-representation. Its \emph{block center} is \(x\) and \emph{length} is \(j\). In dimension \(n\), the block has \emph{good parity} if \(x\in(n-j)/2+\mathbb Z\), and \emph{bad parity} otherwise. To see this parity rule, a block with real \(x\) has sign \((-1)^{2x+j-1}\): the invariant form on the symmetric power is induced by the tensor power of the alternating determinant form on \(\mathbb C^2\), with symmetry sign \((-1)^{j-1}\). A block with nonreal \(x\) is paired with its conjugate dual \([\bar x,j]\). By Schur's lemma, the form on a conjugate-self-dual block's multiplicity space is symmetric when its sign agrees with \((-1)^{n-1}\) and alternating otherwise, in which case the multiplicity is even. This explains the pairing condition below and does not impose any restriction on repetitions of good-parity blocks.
The \emph{associated Langlands parameter} is obtained from the block by substituting \(\operatorname{diag}(\nu(z)^{1/2},\nu(z)^{-1/2})\) into its \(\operatorname{SL}_2(\mathbb C)\)-factor:
\[
 \phi_{[x,j]}:=\bigoplus_{k=0}^{j-1}\chi_x\nu^{(j-1)/2-k}.
\]
An Arthur parameter in dimension \(n\) is specified by a sum \(A\) of blocks of total length \(n\), written \(\dim A\), whose bad-parity blocks admit a partition into pairs \([x,j]+[\bar x,j]\). In dimension zero we use the empty parameter. Thus a bad-parity block with real center occurs an even number of times. We extend \(\phi_A\) additively. For a fixed unitary group, a \emph{Langlands packet} is the finite set of irreducible representations assigned to a Langlands parameter by the local Langlands correspondence \cite[(5.1), Section 5.1]{Ichino}. Following \cite[Section 1.1]{XueFJ}, the \emph{associated Langlands packet} \(\Pi_{\phi_A}\) is the disjoint union of the Langlands packets with parameter \(\phi_A\) over the \emph{pure inner forms} (one for each isometry class of the underlying skew-Hermitian space, \cite[Lemma 2.1(2)]{GGP}). The full \emph{Arthur packet} on a given pure inner form is the set of irreducible constituents of the Arthur representation attached to \(A\), after forgetting its additional finite-group action. Equivalently it is the support of the Arthur character at the identity of that finite group; see \cite[Section 1, p.~54 and (5-3), p.~71]{MoeglinRenard} and \cite[(55), p.~988 and Theorem 11.1]{ArancibiaMezo}. Our classification concerns the associated Langlands packet, not this full Arthur packet; see \cite[Conjecture 7.1]{GGP20} for the problem concerning all members of the latter.
We recall the matching condition of \cite[Section 1.1]{FanBessel}. Two multisets of blocks, with their parity specified, satisfy \(C\) if they admit a partition into pairs
\([x,j]\leftrightarrow[x,j-1]\) with \(j\geqslant2\) in either order, unused blocks of length one, and groups of the following two kinds:
\[
 [x,3]\leftrightarrow [x-\tfrac12,1]+[x+\tfrac12,1],
\]
\[
 [x,3]+[x+\epsilon,1]
 \leftrightarrow
 [x+\tfrac{\epsilon}{2},3]+[x-\tfrac{\epsilon}{2},1],
 \qquad \epsilon\in\{1,-1\}.
\]
The exceptional groups are allowed in either order, use only good-parity blocks, and use at most one copy of \([x,3]\) at a given center on each side. No exceptional group can use \([x,3]\) if the same side contains \([x,1]\). Each occurrence of a block is used at most once. The \emph{ordinary matching condition} allows only the adjacent-length pairs and unused blocks of length one.
For Arthur parameters \(A,B\) with \(\dim A-\dim B=2r\geqslant0\), put
\[
 d(A,B):=\sum_{(\pi,\sigma)\in(\Pi_{\phi_A}\times\Pi_{\phi_B})^{\mathrm{rel}}}m(\pi,\sigma),
\]
where a pair is \emph{relevant} if its underlying spaces satisfy \(V=W\perp Z\) with \(Z\) a sum of \(r\) hyperbolic planes. The algebraic dual of \([x,j]\) is \([-x,j]\), and tensoring a block by \(\chi_y\) shifts its center by \(y\). In \(B^\vee\otimes\mu\), declare a block good if its preimage in \(B\) was good; thus its parity is inherited from \(B\), rather than recomputed after the twist.
In dimension \(n>0\), the full Langlands parameter corresponding to the restricted parameter is represented by a homomorphism from the real Weil group \(\mathbb C^\times\sqcup\jmath\mathbb C^\times\), with \(\jmath^2=-1\) and \(\jmath z\jmath^{-1}=\bar z\), into the semidirect product of \(\operatorname{GL}_n(\mathbb C)\) with that Weil group (the \emph{\(L\)-group} in the convention of \cite[Section 5.1]{Ichino}). The homomorphism is considered up to conjugacy by the dual group \(\operatorname{GL}_n(\mathbb C)\). In this product \(\mathbb C^\times\) acts trivially on the dual group and \(\jmath\) acts by \(g\mapsto J_n{}^t g^{-1}J_n^{-1}\), where \(J_n\) is the antidiagonal matrix with entries \(1,-1,\ldots,(-1)^{n-1}\) from top to bottom; the parameter projects to the identity on the Weil group \cite[Sections 7--8]{GGP}.
\begin{theorem}\label{thm:classification}
Let \(A,B\) be Arthur parameters for real unitary groups with \(\dim A-\dim B=2r\geqslant0\). Then
\[
 d(A,B)=
 \begin{cases}
 1 &\text{if } C(A,B^\vee\otimes\mu),\\
 0 &\text{otherwise}.
 \end{cases}
\]
In the first case, exactly one relevant pair has a nonzero period, of multiplicity one. We call such a pair \emph{distinguished}. Put
\(\psi^{\mathbb C}(z):=\exp(2\pi(\bar z-z))\).
We use the Whittaker parametrization of \cite[Section 1.1]{XueFJ}, with \(\overline{\psi^{\mathbb C}}\) in even dimension. For a parameter \(\phi\) and nontrivial additive character \(\psi'\), write \(\varepsilon(\phi,\psi')\) for the \emph{local root number}, the epsilon factor at \(1/2\) with self-dual additive Haar measure (Fourier inversion for \(\psi'\)); see \cite[Section 3.2]{TateWeil}\cite[Section 5]{GGP}. The \emph{component group} is the group of connected components of the centralizer of the full Langlands parameter in the dual group; in the restricted model the centralizer must preserve the conjugate-dual pairing \cite[Section 4 and Sections 7--8]{GGP}. In dimension zero the component group is trivial. Write \(a_i\) and \(b_j\) for the component-group generators indexed by the distinct conjugate-self-dual unitary characters \(\xi_i\) of \(\phi_A\) and \(\zeta_j\) of \(\phi_B\) of signs \((-1)^{\dim A-1}\) and \((-1)^{\dim B-1}\), respectively. As in \cite[(1.3)]{XueFJ}, each component group is a product of copies of \(\mathbb Z/2\mathbb Z\) with these generators. The distinguished representations have component-group characters \(\eta_A\) and \(\eta_B\) given by
\[
 \eta_A(a_i)=\varepsilon(\xi_i\otimes\phi_B\otimes\mu^{-1},
                         \overline{\psi^{\mathbb C}}),\qquad
 \eta_B(b_j)=\varepsilon(\phi_A\otimes\zeta_j\otimes\mu^{-1},
                         \overline{\psi^{\mathbb C}}).
\]

\end{theorem}
Theorem~\ref{thm:classification} allows both parities and arbitrary repetitions, without further restrictions on the parameters. Ordinary matching is sufficient but not necessary, even on \emph{quasi-split} groups (those with a maximal connected solvable algebraic subgroup over \(\mathbb C\) defined over \(\mathbb R\); \cite[Section 9]{GGP}). Corollary~\ref{cor:examples} constructs counterexamples in every even codimension and arbitrarily large dimension, with the stronger parameter properties stated there. Its proof does not use the Bessel classification.

\subsection{Transfer to Bessel periods}
Write \(\rho^\vee\) for the \emph{smooth contragredient}: the smooth vectors for the dual action on the continuous dual with the topology of uniform convergence on bounded sets, equipped with the topology of locally uniform convergence of orbit maps and all their derivatives \cite[Section 1, pp.~389--390]{CasselmanGlobalization}. The \emph{signature} of a skew-Hermitian form \(q\) is that of the Hermitian form \(-iq\), whose symmetry is \(h(y,x)=\overline{h(x,y)}\), with positive index first.
Here a \emph{unitary dual pair} consists of the isometry groups of Hermitian and skew-Hermitian complex spaces acting on the underlying real space of their complex tensor product. On pure tensors the symplectic form is \(2\operatorname{Re}(h(v_1,v_2)q(w_1,w_2))\), where \(h,q\) are the Hermitian and skew-Hermitian forms, respectively \cite[Section 2.2]{Ichino}. For nonzero spaces these groups are mutual centralizers in the symplectic group. For such a pair \(G\times H\) with smooth Weil representation \(\Omega\), the \emph{full theta lift} \(\Theta(\rho)\) of an irreducible representation \(\rho\) of \(G\) is the quotient of \(\Omega\widehat{\otimes}\rho^\vee\) by the closed span of the vectors \(gv-v\) for the diagonal action of \(g\in G\). When nonzero, it has a unique irreducible quotient, the \emph{small theta lift} \(\theta(\rho)\), by Howe duality \cite[Section 2.2]{Ichino}. We use the splitting characters in \cite[Sections 2.2 and 4.1]{Ichino}: the character attached to a space of dimension \(d\) is \(z\mapsto(z/|z|)^c\), with \(c\in\mathbb Z\) congruent to \(d\) modulo two. We call \(c\) the \emph{angular exponent}.

Here and below, \emph{equal rank} means equal complex dimensions of the two unitary spaces. The transfer theorem uses the Weil representation before complex conjugation. Let \(G=\operatorname{U}(W)\) have signature \((p,q)\) and dimension \(n=p+q>0\). Choose a Hermitian line \(D\) with splitting character \(\mu\); write \(\omega_D\) for the resulting Weil representation of \(G\). Put
\[
 m_D(\pi,\sigma):=
 \dim\operatorname{Hom}_{G}
 (\pi\widehat{\otimes}\sigma\widehat{\otimes}\omega_D,\mathbb C).
\]
For Hermitian spaces \(H\subset H^+=H\perp D\), define
\[
 b(\tau,\rho):=\dim\operatorname{Hom}_{\operatorname{U}(H)}
 \bigl(\tau\widehat{\otimes}\rho,\mathbb C\bigr)
\]
for representations of \(\operatorname{U}(H^+)\) and \(\operatorname{U}(H)\), respectively. A nonzero element of this space of invariant forms is a \emph{Bessel period} in codimension one.
\begin{theorem}\label{thm:transfer}
Let \(\pi,\sigma\) be irreducible unitarizable representations of \(G\).
Choose an even integer \(L=2a\) sufficiently large, a Hermitian space \(H\)
of signature \((q+a,p+a)\), and splitting characters \(\chi_W,\chi_H\).
For \(H^+=H\perp D\), use \(\chi_{H^+}=\chi_H\mu\).
If the angular exponent of \(\chi_H\) is sufficiently large and positive,
the small theta lifts \(\theta_0\) and \(\theta_1\) from \(G\) to
\(\operatorname{U}(H)\) and \(\operatorname{U}(H^+)\), respectively, satisfy
\begin{equation}\label{eq:transfer-product}
 m_D(\pi,\sigma)=
 b\bigl(\theta_1(\pi^\vee),\theta_0(\sigma)^\vee\bigr)
 b\bigl(\theta_1(\sigma^\vee),\theta_0(\pi)^\vee\bigr).
\end{equation}
\end{theorem}
For a finite family of representations, one can first choose a common gap and then a common angular exponent satisfying the separation inequality of Section~\ref{sec:stable-separation}. The simultaneous choice for the four packets used in the classification is given in Section~\ref{sec:packet-equal}.

\subsection{Outline of the proof}
Xue transfers tempered Fourier--Jacobi periods to Bessel periods by theta correspondence \cite[Section 3]{XueFJ}. Chen, Chen and Zou use large lifts and seesaw identities (identifications of invariant functionals for dual pairs with opposite inclusions) for the basic tempered symplectic-metaplectic case \cite[Theorem 1.0.1 and Sections 5.2, 6.2]{ChenChenZou}. Outside generic packets, a nonzero period on the reverse full lifts does not by itself give a period on the irreducible quotients.

Geng and Xue prove that homological theta lifts are Hausdorff Casselman--Wallach representations, and establish an induction formula for their Euler--Poincar\'e characteristic \cite[Section 1 and Theorems 1.1--1.3]{GengXue}. Geng and Wu obtain results on full lifts and the vanishing of higher lifts for Archimedean dual pairs of general linear groups \cite[Theorems 1.1--1.4]{GengWu}. Yang computes the generalized Whittaker quotients of homological theta lifts for real classical dual pairs \cite[Section 1.1]{YangWavefront}. Our problem for unitary groups requires control of the full lifts themselves and of the descent of periods to both Langlands quotients.

Proposition~\ref{prop:stable} uses irreducibility in the \emph{stable range}, where both target signature indices are at least the source dimension \cite[Theorem A, p.~180, and Table 1, p.~185]{LokeMa}, to compute the forward parameter. For even gap the reverse full lift is a quotient of the original standard module. By uniqueness, the two nonzero periods give proportional functionals annihilating both quotient kernels.

Section~\ref{sec:standard} records the model conventions and the uniqueness bound of Lemma~\ref{lem:labels}. Sections~\ref{sec:corankone}--\ref{sec:equal} establish the results on full theta lifts and infinitesimal characters (\cite[Definition 5.3]{AdamsVogan} for the latter notion) needed for irreducibility of full theta lifts in equal rank. Section~\ref{sec:stable} proves the transfer theorem by combining these results with stable-range lifting and descent. Section~\ref{sec:classification} derives the classification from \cite[Theorem 1.1]{FanBessel}, first in equal rank and then in positive even codimension. Section~\ref{sec:examples} constructs independent counterexamples to ordinary matching.
\section{Models, standard modules and uniqueness of periods}\label{sec:standard}
\subsection{Conventions for Fourier--Jacobi models}\label{sec:models}
For a connected \emph{reductive algebraic group} (one with no nontrivial connected normal algebraic subgroup of unipotent matrices after complexification), a \emph{Borel subgroup} is a maximal connected solvable subgroup over \(\mathbb C\), and a \emph{parabolic subgroup} contains a Borel after complexification. For a Borel \(B\) defined over \(\mathbb R\), with \emph{unipotent radical} \(N\) (its largest connected normal unipotent algebraic subgroup) and quotient torus \(T=B/N\) (an algebraic group isomorphic over \(\mathbb C\) to a product of multiplicative groups), a \emph{Whittaker datum} is the conjugacy class, under the real points of the reductive group, of the pair \((B,\vartheta)\), where \(\vartheta\) is a unitary character of \(N(\mathbb R)\) whose stabilizer in \(T(\mathbb R)\) is the image of the real points of the center of the reductive group. A packet is \emph{generic} if some member \(\pi\) on the quasi-split form admits a \emph{Whittaker functional}, a nonzero continuous linear functional \(\lambda\) satisfying \(\lambda(\pi(u)v)=\vartheta(u)\lambda(v)\) for every \(u\in N(\mathbb R)\) and \(v\in\pi\); see \cite[Sections 9--10]{GGP}.

For \(r>0\), choose dual isotropic bases \(z_1,\ldots,z_r\) and \(z_{-1},\ldots,z_{-r}\) of \(Z\), with \(q_V(z_i,z_{-j})=\delta_{ij}\).
Let \(U\) be the unipotent radical of the stabilizer of the flag
\(\langle z_r\rangle\subset\cdots\subset\langle z_r,\ldots,z_1\rangle\).
In this construction \(S_V:=U\rtimes\operatorname U(W)\). Put
\[
 \psi_U(u):=\psi\left(-\operatorname{Tr}_{\mathbb C/\mathbb R}
               \sum_{i=1}^{r-1}q_V(z_{-i-1},uz_i)\right),
\]
where \(\operatorname{Tr}_{\mathbb C/\mathbb R}(z)=z+\bar z\) and the empty sum is zero. This character is invariant under conjugation
by \(\operatorname U(W)\), which fixes \(Z\) pointwise. Extend \(\psi_U\) to
\(S_V\) by making it trivial on \(\operatorname U(W)\).
The \emph{Jacobi group} of \(W\) is the semidirect product of \(\operatorname U(W)\) with the \emph{Heisenberg group} on the underlying real space \(W_{\mathbb R}\): the latter is \(W_{\mathbb R}\times\mathbb R\) with product \((w,t)(w',t')=(w+w',t+t'+\tfrac12\operatorname{Re}q_W(w,w'))\). The smooth \emph{Weil representation} \(\omega_{\psi,\mu}\) of the Jacobi group is obtained from the unique irreducible unitary Heisenberg representation of central character \(\psi\) by extending it to the semidirect product of the Heisenberg group with the \emph{circle metaplectic cover} of the symplectic group (the double cover times the circle modulo \(\{(1,1),(-1,-1)\}\); take the nontrivial double cover in positive dimension \cite[Section 1.2]{PaulI} and \(\{1,-1\}\) over the trivial group in dimension zero), then taking smooth vectors and pulling back along the splitting (homomorphic section) determined by \(\mu\); see \cite[Sections 1.2 and 2.1--2.2]{XueFJ} and \cite[Section 2.2]{Ichino}. For \(r>0\), inflate this representation along the projection from \(S_V\) onto the Jacobi subgroup associated with \(W\perp\langle z_1,z_{-1}\rangle\), and put \(\nu_{\psi,\mu}:=\psi_U\otimes\omega_{\psi,\mu}\).
For \(r=0\), set \(U=\{1\}\), \(S_V=\operatorname U(W)\), and \(\psi_U=1\). Then \(\nu_{\psi,\mu}\) is the restriction of \(\omega_{\psi,\mu}\) to this group.

\emph{Semialgebraic sets} are finite Boolean combinations of real polynomial equalities and inequalities; semialgebraic maps have semialgebraic graphs. A \emph{Nash manifold} has a finite atlas of charts onto open semialgebraic subsets of Euclidean spaces, with smooth semialgebraic transition maps \cite[Definitions 3.1.2 and 3.3.2, Theorem 3.1.4]{AizenbudGourevitch}. A smooth semialgebraic function on a Nash manifold is a \emph{Nash function}. A \emph{Nash group} is a Nash manifold whose multiplication and inversion are Nash maps; it is \emph{almost linear} if it admits a Nash homomorphism to some \(\operatorname{GL}_k(\mathbb R)\) with finite kernel. The real linear algebraic groups and closed Nash subgroups used below are almost linear. A smooth Fr\'echet representation \(F\) of such a group has \emph{moderate growth} if, for every continuous seminorm \(p\) on \(F\), there are a continuous seminorm \(q\) on \(F\) and a positive Nash function \(b\) on the group such that \(p(gv)\leqslant b(g)q(v)\) for all \(g,v\) \cite[Section 1.3]{ChenSun}.

For a maximal compact subgroup \(K\) of a reductive group, \emph{\(K\)-finite vectors} (with finite-dimensional \(K\)-orbit spans) carry the differentiated Lie algebra and \(K\)-actions. They form a \emph{Harish--Chandra module} if finitely generated for the Lie algebra action and each irreducible \(K\)-representation occurs with finite multiplicity \cite[Sections 1 and 4]{BernsteinKroetz}. \emph{Casselman--Wallach representations} are smooth Fr\'echet representations (on complete metrizable locally convex spaces) of moderate growth with such underlying modules. The Casselman--Wallach equivalence identifies the two categories; their objects have \emph{finite length} (a finite composition series) \cite[Section 1.4]{XueFJ}\cite[Sections 1 and 9.1]{BernsteinKroetz}.

For a parabolic subgroup \(P=LU\), where \(U\) is its unipotent radical and \(L\) a \emph{Levi subgroup} (a reductive subgroup mapping isomorphically onto \(P/U\)), we take \emph{normalized smooth induction} of a representation \(\tau\) of \(L\) in the right-translation convention: its functions satisfy
\[
 f(lug)=\delta_P(l)^{1/2}\tau(l)f(g),
 \qquad \delta_P(l)=|\det(\operatorname{Ad}(l)|_{\operatorname{Lie}_{\mathbb R}(U)})|.
\]
Here \(\delta_P\) is the modular character. Normalized parabolic induction in stages uses multiplicativity of these determinants; see \cite[Section 2.3 and (2.4.5)]{BeuzartPlessis}.
Weil representations and general homology coefficients are smooth Fr\'echet representations of moderate growth, without a finite-length assumption. Following \cite[Section 1.4]{XueFJ}, a representation \(\pi\) is \emph{tempered} if it is unitarizable and each matrix coefficient \(\langle\pi(g)v,w\rangle\) for smooth vectors \(v,w\) is bounded in absolute value by a constant times Harish--Chandra's function \(\Xi_G\) on the group \(G\). Here \(\Xi_G\) is the coefficient of a unit vector fixed by a maximal compact subgroup in the normalized induction of the trivial representation from a minimal real parabolic subgroup (one minimal among the real parabolic subgroups); see \cite[Sections 1.5, 2.3 and (2.2.3)]{BeuzartPlessis}.

\subsection{Induction and theta coinvariants}
For a group of real points \(J\) of one of the real linear algebraic groups used below and a smooth Fr\'echet representation \(F\) of moderate growth, write \(\mathfrak j\) for the complexified Lie algebra of \(J\) and \(K\) for a maximal compact subgroup. We use \emph{Schwartz homology} \(H_i^{\mathcal S}(J,F):=H_i(\mathfrak j,K;F)\), the relative Lie algebra homology in the convention of \cite[Theorem 7.7, Proposition 5.13]{ChenSun}. Its degree-zero group is the space of \emph{algebraic coinvariants}, the quotient by the linear span of \(gv-v\) for \(g\in J, v\in F\), not necessarily Hausdorff. For a continuous chain map \(f:C_\bullet\to D_\bullet\) of nonnegative Fr\'echet complexes inducing an isomorphism on zeroth homology, the surjection \((x,y)\mapsto f_0(x)+d_1y\) from \(C_0\oplus D_1\) to \(D_0\) is open. Thus the homology isomorphism is topological, even for nonclosed boundaries; cf.~\cite[Lemma 8.6]{ChenSun}.
Let \(\Omega\) denote the smooth Weil representation of a unitary dual pair \(G\times H\). For a Casselman--Wallach representation \(M\) of \(G\) put
\[
 T_0^G(M):=(\Omega\widehat{\otimes}M)_G,
\]
where the subscript \(G\) denotes the quotient by the closed span of the vectors \(gv-v\), the \emph{Hausdorff coinvariant space}. Thus \(\Theta(\rho)=T_0^G(\rho^\vee)\). We need only this Hausdorff quotient.
A Fr\'echet space is \emph{nuclear} if each continuous seminorm \(p\) admits \(q\geqslant p\) for which the canonical map between the Banach completions modulo their seminorm kernels, from \(q\) to \(p\), is a sum of rank-one operators with summable norms \cite[Definition 50.1, p.~510; Definition 47.2 and Proposition 47.2, pp.~478, 481--482]{Treves}. For Schwartz functions and sections on Nash manifolds use \cite[Definitions 4.1.1, 5.1.2]{AizenbudGourevitch} and, with Fr\'echet coefficients, \cite[Section 2.1, Definition 6.1]{ChenSun}. Scalar Schwartz spaces and Casselman--Wallach representations are nuclear \cite[Section 2.1]{ChenSun}\cite[Corollary 5.6]{BernsteinKroetz}. Nuclearity is preserved by closed subspaces, Hausdorff quotients, completed tensor products and countable \emph{inverse limits} (spaces of tuples compatible with the transition maps) \cite[Appendix A, pp.~185, 187]{CasselmanHechtMilicic}. Completed projective tensoring of a strict exact sequence of nuclear Fr\'echet spaces with another nuclear Fr\'echet space is strictly exact \cite[Lemma A.3]{CasselmanHechtMilicic}; here \emph{strictness} means that the injection has closed image with its induced topology and the surjection has the quotient topology.

For a group \(G\) of real points of a real linear algebraic group, a closed Nash subgroup \(H\) of \(G\), and a smooth moderate-growth representation \(E\) of \(H\), write \(\operatorname{ind}_H^G E\) for \emph{unnormalized Schwartz induction}. In our right-translation model its sections satisfy \(f(hg)=E(h)f(g)\); the space is the image of \(F\mapsto (g\mapsto\int_H E(h^{-1})F(hg)\,d_rh)\) on the space \(\mathcal S(G,E)\) of \(E\)-valued Schwartz functions, with the quotient topology, where \(d_rh\) is right Haar measure. Inversion converts this formula to \cite[Section 6.2, (40)]{ChenSun}. If \(H=P\) is parabolic in a real reductive group, the quotient \(P\backslash G\) is compact; normalized smooth induction from \(\tau\) is consequently \(\operatorname{ind}_P^G(\delta_P^{1/2}\tau)\). In general, for modular characters we use \(\delta_H(h)=|\det\operatorname{Ad}(h)|\) on the real Lie algebra, as in \cite[(6)]{ChenSun}. A group is \emph{unimodular} when this character is identically one, equivalently when left and right Haar measures agree.

\subsubsection{Quotients and tensor products}\label{sec:coinvariant-quotients}
We first describe the behavior of Hausdorff coinvariants under quotients and tensor products. For a representation \(F\), let \(R_F\) be the linear span of the diagonal group differences \(gv-v\). If \(L\) is a closed invariant subspace, the inverse image in \(F\) of the closed space of differences in \(F/L\) is \(\overline{L+R_F}\). Consequently \((F/L)_G\) is the quotient of \(F_G\) by the closure of the image of \(L\). No closedness of a sum of two closed subspaces is needed. If \(F\) and \(E\) are nuclear Fr\'echet and the group acts trivially on the second factor, strict tensor exactness identifies the kernel of \(F\widehat\otimes E\to F_G\widehat\otimes E\) with \(\overline{R_F}\widehat\otimes E\). By density of elementary tensors this is precisely the closed span of the differences in \(F\widehat\otimes E\). For two commuting group actions, the iterated Hausdorff quotients in either order are the quotient by the closure of the sum of the two relation spaces. These identifications are topological by the quotient topology and preserve any commuting partner action.

\subsubsection{Finite length and right exactness}\label{sec:coinvariant-finite}
By compact averaging, a dense equivariant map from a finite-length Harish--Chandra module into a smooth moderate-growth Fr\'echet representation surjects onto each compact \emph{isotypic component} (the sum of copies of a fixed irreducible compact type), since its projected image is finite dimensional and dense. The target is Casselman--Wallach with underlying module a quotient of the source. Applied to the closure of a continuous equivariant image of a Casselman--Wallach representation, the Casselman--Wallach equivalence gives surjectivity onto that closure, hence closed image.
In the \emph{Fock model}, the Weil representation (also called the oscillator representation) on vectors finite under a maximal compact subgroup of the metaplectic group is realized by polynomials; the constant polynomial is the \emph{vacuum vector} \cite[Section 7.5]{Ichino}\cite[Appendix A.1]{LokeMa}. For irreducible \(M\), let \(D\) be the algebraic diagonal \((\mathfrak g,K)\)-coinvariant of these polynomials tensored with the Harish--Chandra module \(M_K\), where \(\mathfrak g,K\) are the complexified Lie algebra and a maximal compact subgroup of \(G\). The equivariant map \(p\mapsto(v\mapsto[p\otimes v])\) lands in the \emph{restricted dual} (the \(K\)-finite linear forms) of \(M_K\) tensored with \(D\): each polynomial pairs only with a finite sum of compact isotypic components of \(M_K\), which is finite dimensional. Its image is a submodule of a direct sum of copies of the simple dual. Schur's lemma and the fact that evaluation spans \(D\) give surjectivity. Every element in the intersection of the kernels defining Howe's maximal isotypic quotient vanishes under composition of this map with any linear functional on \(D\). Since these functionals separate points of \(D\), the map factors through that quotient on the metaplectic covers \cite[Theorem 2.1 and Lemma 2.2, pp.~538--539]{HoweTranscending}; thus \(D\) has finite length. Splitting twists do not change this. Its dense image in \(T_0^G(M)\) gives the Casselman--Wallach property by the preceding compact averaging argument. If \(G=1\) the oscillator is a character; if \(H=1\) the relevant compact type of \(M\) is finite-dimensional. Induct on the length of \(M\). In the quotient sequence the first term has closed image by the preceding argument. Exactness on compact-finite vectors then makes the middle term a finite-length Harish--Chandra globalization, proving \emph{right exactness} (preservation of cokernel sequences). This does not assert Hausdorffness of the algebraic homology.

\subsubsection{Standard modules and infinitesimal characters}\label{sec:standard-data}
For an irreducible representation \(J\) of \(\operatorname U(p,q)\), with \(n=p+q\), its \emph{standard module} is the normalized parabolic induction
\[
\begin{gathered}
 M_J:=\alpha_1\times\cdots\times\alpha_k\rtimes E,\qquad
 \alpha_i(z)=(z/|z|)^{l_i}\nu(z)^{s_i},\\
 l_i\in\mathbb Z,\quad \operatorname{Re}s_1\geqslant\cdots\geqslant\operatorname{Re}s_k>0,
\end{gathered}
\]
where \(s_i\) is the \emph{radial exponent} of \(\alpha_i\), \(0\leqslant k\leqslant\min(p,q)\), and \(E\) is irreducible tempered on \(\operatorname U(p-k,q-k)\). We include all factors of real exponent zero in \(E\) (see \cite[Lemma 3.2]{Ichino}). Here \(\times\) and \(\rtimes\) denote normalized parabolic induction in the general linear and unitary group, respectively. The Langlands quotient of \(M_J\) is \(J\), its unique irreducible quotient, which occurs with multiplicity one \cite[Theorem 6.1 and p.~100, after (15.1d)]{AdamsVogan}. Its Langlands parameter is
\[
 \phi_J=\phi_E\oplus\bigoplus_{i=1}^k\bigl(\alpha_i\oplus(\alpha_i^c)^{-1}\bigr),
\]
see \cite[Section 1.1]{XueFJ}. For the complexified Lie algebra \(\mathfrak g\), let \(U(\mathfrak g)\) be its universal enveloping algebra (the unital associative algebra generated by \(\mathfrak g\) with relations \(XY-YX=[X,Y]\)). Write \(\mathsf S\) for the enveloping-algebra anti-automorphism (the \emph{antipode}) with \(\mathsf S(X)=-X\) on Lie algebra elements. The center acts by scalars on \(M_J\) \cite[Theorem 6.1 and p.~100]{AdamsVogan}; this algebra character is the \emph{infinitesimal character}, determined by the Langlands parameter.

For \(u\geqslant 1\) let
\[
 \rho_u:=\bigl((u-1)/2,(u-3)/2,\ldots,-(u-1)/2\bigr),
\]
and let \(\rho_0\) be the empty sequence. The \emph{shifted Harish--Chandra isomorphism} identifies the center of \(U(\mathfrak{gl}_u(\mathbb C))\)
with symmetric polynomials in \(u\) variables (apply
\cite[Theorem 5.44]{KnappLie} to the traceless summand and retain the
central trace coordinate). The \emph{Harish--Chandra coordinates} of a
scalar infinitesimal character are the unordered coordinates of the
evaluation point for these polynomials. For a \emph{highest weight} \(\lambda\) relative to the upper triangular Borel (the eigenvalue functional of the diagonal Lie algebra on a vector annihilated by the strictly upper triangular Lie algebra),
they are the entries of \(\lambda+\rho_u\) by
\cite[Equation (5.43)]{KnappLie}. The character is \emph{regular} if
these entries are distinct and \emph{singular} otherwise.

\subsection{Uniqueness on standard modules}
\subsubsection{Reduction to equal rank}\label{sec:reduce-equal}
We first extend the induction identity in \cite[Proposition 4.2]{XueFJ} to the Casselman--Wallach coefficients used here, with \(\pi\) having a scalar infinitesimal character. If \(V=W\perp Z\) and \(\dim Z=2r>0\), write \(\mu(z)=(z/|z|)^{1+2k}\). For real \(t_1,\ldots,t_r\) outside a countable union of proper polynomial zero sets,
\begin{equation}\label{eq:codimension-reduction}
 m(\pi,\sigma)
   =m(\pi,\gamma_1\times\cdots\times\gamma_r\rtimes\sigma),
 \qquad
 \gamma_j=(z/|z|)^{2k}\nu^{it_j}.
\end{equation}
The right side is an equal-rank multiplicity. The auxiliary characters can be chosen simultaneously for any finite family of coefficients.

We first take \(\mu=\mu_0\), where \(\mu_0(z)=z/|z|\). Let \(G=\operatorname U(V)\), \(X=\langle z_r,\ldots,z_1\rangle\) with this ordered basis, and let \(P=N\rtimes(\operatorname{GL}_r(\mathbb C)\times\operatorname U(W))\) be its stabilizer with unipotent radical \(N\). Put \(\tau=\nu^{s_1}\times\cdots\times\nu^{s_r}\) and \(\sigma^+=\tau\rtimes\sigma\). Here a \emph{principal series} of \(\operatorname{GL}_j(\mathbb C)\) means normalized induction of a quasi-character of its upper triangular subgroup; see \cite[Section 5.2, Lemma 5.2.6]{PaulI}. For \(m(\pi,\sigma^+)\), the tensor identity identifies \(\sigma^+\widehat\otimes\overline{\omega_V}\) with the Schwartz induction from \(P\) of \(\tau\widehat\otimes\sigma\widehat\otimes\overline{\omega_V}|_P\), with the normalizing half-modulus; see \cite[Proposition 7.4]{ChenSun}. Here \(\omega_V\) is the Weil representation for \(\mu_0\). In its mixed model on \(\mathbb C^r\), the quotient by sections flat at zero (all derivatives vanish there) has a complete Taylor filtration. A \emph{complete decreasing filtration} means a filtration by closed subspaces for which the space is the topological inverse limit of the quotients. Its degree-\(k\) coefficients have trivial \(N\)-action and consist of the principal series tensored with a finite-dimensional symmetric power and the residual Weil coefficient \cite[(2.5) and Lemmas 2.3--2.4]{XueFJ}. These terms are supported on the zero row. On the open part, evaluation at the last coordinate row \(e_r\) and \cite[Lemma 2.2]{XueFJ} give induction from
\[
 Q=N\rtimes(R_r\times\operatorname U(W)),\qquad
 R_j=\{g\in\operatorname{GL}_j(\mathbb C):e_jg=e_j\},
\]
where \(e_j\) is the last coordinate row of length \(j\). The coefficient is \(\tau|_{R_r}\) tensored with \(\sigma\) and the residual conjugate Weil coefficient, with determinant and modulus twists on \(R_r\). All these twists are independent of the \(s_j\). We describe the \emph{mirabolic restriction} (restriction to \(R_r\)) needed to prove vanishing on the boundary, following the geometry of \cite[Section 5]{XueBessel}.

Write \(G_j=\operatorname{GL}_j(\mathbb C)\), \(B_j\) for its upper triangular subgroup, and \(N_j\) for the upper unitriangular subgroup; put \(G_0=B_0=\{1\}\). Take \(\Psi(z)=\overline{\psi(\operatorname{Tr}_{\mathbb C/\mathbb R}z)}\). For \(1\leqslant d<j\) put \(D_{d,j}=R_j\cap P_{d,j-d}\), where \(P_{d,j-d}\) is the upper block parabolic of \(G_j\). Its projection onto the diagonal blocks is \(\operatorname{GL}_d(\mathbb C)\times R_{j-d}\). We show inductively that a principal series of \(G_j\) restricted to \(R_j\) has a subrepresentation \(\operatorname{ind}_{N_j}^{R_j}\vartheta_j\) obtained by successively retaining the open parts, where \(\vartheta_j(n)=\prod_{a=1}^{j-1}\Psi(n_{a,a+1})\). Its quotient is obtained by finitely many successive support filtrations and complete Taylor filtrations, with finite refinements at each degree. Every terminal term is induced from some \(D_{d,j}\), \(1\leqslant d<j\), with diagonal coefficient \(\tau_d\widehat\otimes E'\). Here \(\tau_d\) is a shifted principal series involving \(d\) distinct original radial variables, possibly tensored with a finite-dimensional algebraic factor, and \(E'\) is a residual smooth moderate-growth nuclear coefficient. The off-diagonal block acts trivially. We need neither a classification of \(E'\) nor a single flattened filtration of the quotient.

\emph{The flag orbits.} The space \(G_j/R_j\) identifies with nonzero rows by \(g\mapsto e_jg^{-1}\): left multiplication by \(b\in B_j\) sends the row to its product with \(b^{-1}\) on the right. Thus the orbits on \(B_j\backslash G_j\) under \(R_j\) are indexed by the first nonzero coordinate \(i+1\), \(0\leqslant i<j\). The nested closed unions of orbits are defined by the first \(i\) coordinates vanishing. At the permutation representative obtained by moving coordinate \(i+1\) last, leaving the others in order, the stabilizer consists of matrices in \(R_j\) with upper-left block in \(B_{j-1}\) and last column supported above the diagonal in its first \(i\) rows. This follows from the upper triangular entry constraints in the permuted order and the fixed last row. In particular, when \(i>0\) it is the inverse image in \(D_{i,j}\) of \(B_i\times B_{j-i-1}\), with the second Borel embedded in \(R_{j-i}\) with zero translation column. It contains the full upper-right rectangular radical of \(D_{i,j}\). In each successive open complement of a deeper closed union, the new orbit is closed. Its Taylor quotients are Schwartz sections with coefficients in symmetric powers of the complexification of the \emph{conormal space} (the dual of the quotient of the ambient tangent space by the orbit tangent space) \cite[Section 1.6 and Propositions 8.2--8.3]{ChenSun}. The stabilizer is connected solvable. On each complexified finite-dimensional jet factor its unipotent radical acts by unipotent operators. Triangularizing the action of the complexified solvable Lie algebra gives a finite invariant flag with one-dimensional character quotients, on which the radical acts trivially. The flag is group-invariant by connectedness. Thus all shifts from this factor are fixed, independently of the inducing exponents. The original inducing character restricts on the first \(B_i\) to \(i\) distinct original variables, since only the moved diagonal coordinate is fixed to one. Induction in stages through \(D_{i,j}\) now gives the required leading \(\operatorname{GL}_i\) block. There is no need to analyze the remaining induced coefficient.

\emph{Fourier recursion.} For \(i=0\), the stabilizer is \(B_{j-1}\) embedded with zero column. In the coordinates \(\operatorname{diag}(g,1)n(v)\), \(g\in G_{j-1}\), \(v\in\mathbb C^{j-1}\) a column, \(n(v)=\left(\begin{smallmatrix}1_{j-1}&v\\0&1\end{smallmatrix}\right)\), the open sections are a smaller principal series times Schwartz functions of \(v\). Right translation by \(n(w)\) replaces \(v\) by \(v+w\), and translation by \(\operatorname{diag}(h,1)\) replaces \((g,v)\) by \((gh,h^{-1}v)\). Fourier transform with kernel \(\Psi(-yv)\), with \(y\) a row, therefore gives multiplication by \(\Psi(yw)\) and row transport \(y\mapsto yh\), the latter with factor \(\nu(\det h)\). Absorb this determinant modulus into the smaller principal series. Taylor expansion at zero frequency gives a complete filtration with finite-dimensional symmetric powers of the complexified real coordinate space, tensored with that principal series; translations act trivially on each graded piece, because their multiplier is one modulo positive degree. This gives \(d=j-1\).

On the nonzero frequencies, evaluation at \(e_{j-1}\) identifies the open sections with induction from \(R_{j-1}\ltimes\mathbb C^{j-1}\): the inducing coefficient is the restricted smaller principal series and the column group acts by \(w\mapsto\Psi(e_{j-1}w)\). For a vector-valued section \(\Phi\) on the nonzero rows the map is \(g\mapsto(g\Phi)(e_{j-1})\). Its inverse at \(y=e_{j-1}h\) sends an induced section \(f\) to \(\widetilde\tau(h)^{-1}f(\operatorname{diag}(h,1))\), where \(\widetilde\tau\) is the smaller series with the determinant twist absorbed. Left equivariance gives independence of \(h\). For the topology, cover the nonzero row space by the finitely many regions where a coordinate satisfies \(|y_k|>\|y\|/(2\sqrt{j-1})\). Complete the row \(y\) to a matrix \(h(y)\) using the coordinate rows other than the \(k\)-th row. Its determinant is \(\pm y_k\); entries of \(h\), its inverse and their derivatives are polynomially bounded in \(\|y\|+\|y\|^{-1}\) on this region. A smooth partition of unity on the unit sphere, pulled back radially, has the same bounds. The inverse map above and its forward map thus take Schwartz seminorms to bounded sums of Schwartz seminorms, using the moderate-growth action and its differentiated action on the smaller principal series. This proves the topological identification, including flatness at zero.

Apply the induction hypothesis to the smaller restriction. A block \(D_{d,j-1}\) with \(d\leqslant j-2\) extends, on adjoining the column group, to \(D_{d,j}\); the new character only uses the last coordinate, in the residual block, and is trivial on the upper-right rectangular radical. Thus the leading block persists and no exponent variable is repeated. If all steps are open, extending \(N_{j-1}\) by the column group gives \(N_j\), and the characters multiply to \(\vartheta_j\). The base case \(j=1\) has \(R_1=N_1=\{1\}\). This proves the asserted iterated embedding and the description of the other terms. All twists are fixed, all finite flags and Taylor degrees are countable, and the recursion decreases \(j\); the exactness and completeness arguments below apply successively, without flattening the nested filtrations.

\emph{Extraction in the unitary group.} We now extract these leading blocks in the unitary group. For \(d<r\), let \(X_d\) be spanned by the first \(d\) vectors in the chosen reversed isotropic basis, \(P_d\) its stabilizer, \(U_d\) the radical of \(P_d\), and \(V_d=X_d^\perp/X_d\). The subgroup \(K_d=N\rtimes(D_{d,r}\times\operatorname U(W))\) of \(P_d\) contains \(U_d\).

To see the effect on the coefficient, write the original isotropic, residual, dual-isotropic blocks as \(X,W,X^\vee\). An element of \(U_d\) in the mixed-model coordinates \(m(a)n(b)z(c)\) of \cite[(2.5)]{XueFJ} has
\[
 a=\begin{pmatrix}1_d&T\\0&1_{r-d}\end{pmatrix},\qquad b_{>d}=0,\qquad c_{>d,>d}=0.
\]
Indeed \(U_d\) is the identity on the three successive quotients for \(X_d\subset X_d^\perp\subset V\). In the \(X,W,X^\vee\) coordinates this forces the indicated upper-block matrix and support of the \(X\)-to-\(W\) block, as well as vanishing of the lower-right dual-isotropic block of the central parameter. More explicitly, the upper-middle and upper-right blocks of \(m(a)n(b)z(c)\) are \(ab\) and \(a(c+bb'/2)\), where \(b'\) is the middle-to-dual block determined by the skew-Hermitian form on \(W\). Multiplication by \(a^{-1}\) leaves the last \(r-d\) rows unchanged, and \(bb'\) has zero last \(r-d\) rows once \(b_{>d}=0\). Hence the stated conditions hold for the central parameter itself. Conversely the indicated conditions give precisely such radical elements, by the same block criterion. At \(e_r\) the mixed-model Jacobi factors are trivial because \(e_rb=0\) and \(e_rce_r^*=0\), where \(*\) denotes conjugate transpose. There is no assertion that the whole last row of \(c\) vanishes. The \(a\)-part acts trivially on the inflated diagonal coefficient, and the determinant and modulus twists are trivial on \(U_d\).

Hence the entire coefficient factors through \(K_d/U_d=\operatorname{GL}_d(\mathbb C)\times K'_d\), where \(K'_d\) is the residual subgroup of \(\operatorname U(V_d)\). The leading block of the mixed-model action contributes only a fixed determinant character. Induction in stages through \(P_d\) gives normalized parabolic induction from \(\tau_d\) tensored with a residual unitary Schwartz induction, after absorbing fixed half-modulus shifts. The latter coefficient need not have an infinitesimal character or be irreducible. The original zero-orbit jets are the case \(d=r\); for \(r=1\) there is no further mirabolic boundary.

\emph{Vanishing of the boundary.} For every boundary term (including the initial jets, \(d=r\)), the trace of the first complexified Levi factor \(\mathfrak{gl}_d\) acts, after taking each irreducible finite-dimensional tensor factor, by \(\Lambda=\sum_{j\in J}s_j+h\), with \(|J|=d>0\) and \(h\) fixed independently of the radial variables. The central element \(z\) with Harish--Chandra polynomial \(\prod_{|I|=d}(\sum_{i\in I}x_i-\Lambda)\) annihilates the normalized induction, where \(I\) runs over the \(d\)-element subsets of \(\{1,\ldots,\dim_{\mathbb C} V\}\). For this projection, order the enveloping algebra by the radical, the Levi and the opposite radical. The center has split-center weight zero, so every term involving the opposite radical has a radical factor on the left. Modulo the terms with a radical factor on the left, the remaining Levi term is central there by equivariance of the projection under the Levi. Choose the opposite radical roots positive. If \(\rho_{\mathfrak u}\) is the half-sum of the radical roots, the shifted Harish--Chandra polynomial of that Levi term is the original polynomial restricted to the Levi variables translated by \(-\rho_{\mathfrak u}\), by composing the projection to the Levi with its Harish--Chandra projection \cite[(5.38)--(5.43)]{KnappLie}. Evaluation on the inducing fiber includes the half-modulus with differential \(\rho_{\mathfrak u}\), canceling this translation. Thus the normalized Levi projection is the original symmetric polynomial viewed as a polynomial symmetric in the coordinates of each Levi block. It contains the trace-minus-\(\Lambda\) factor from the first block (Levi root shifts have trace zero). Evaluation at the identity, followed by right translation, gives annihilation everywhere, without a condition on the residual infinitesimal character. Take products along composition series for reducible tensor factors. Evaluation on \(\pi^\vee\) is a nonzero polynomial since \(J\ne\varnothing\); thus \(\mathsf S(z)\) acts by a nonzero scalar on \(\pi\) off countably many proper zero sets.

For connected \(G\), if \(zF=0\) and \(\mathsf S(z)\) acts on \(E\) by a nonzero scalar, take a \emph{strong projective resolution} of \(F\): an exact augmented complex with continuously split surjections onto its successive images, whose terms lift equivariant maps through such surjections \cite[Definitions 1.5 and 5.11]{ChenSun}. The action of \(z\) is a chain endomorphism (centrality and connectedness make it equivariant). Since it induces zero on \(F\), lift its degree-zero map through the first differential; inductively the difference between its degree-\(j\) map and the homotopy already constructed takes values in the cycles, so relative projectivity lifts that difference through the next differential. This gives a null homotopy for \(z\). Tensoring with \(E\) preserves split exactness and projectivity \cite[Propositions 5.4--5.5]{ChenSun}. On coinvariants the action equals \(1\otimes\mathsf S(z)\) by \cite[Lemma 4.6]{ChenSun} and density, using Hausdorffness of the projective coinvariants \cite[Theorem 5.9]{ChenSun}. Thus every homology vanishes.

We detail the two limit arguments used here. Suppose \(F=\varprojlim_j F_j\) is a nuclear Fr\'echet space written as the limit of the quotients of a complete decreasing filtration, and \(E\) is nuclear Fr\'echet. Every continuous seminorm of \(F\) is dominated by the pullback of a seminorm on some \(F_j\). When the stages are smooth moderate-growth modules with equivariant transition maps, this gives moderate growth of \(F\) from the bound at that stage; smoothness is coordinatewise in the projective limit. In the filtrations above all finite stages are closed subquotients of the original Schwartz sections, or their induced representations. Smoothness descends through a quotient by lifting each vector, and moderate growth descends by taking the infimum of the bounding seminorm over its lifts; both properties restrict to closed invariant subspaces. The Schwartz sections are nuclear by the finite-chart construction of \cite[Definition 6.1]{ChenSun} (local spaces are completed tensors with the nuclear coefficient), and nuclearity passes to closed subquotients. This applies to the zero-row jets, the flag-orbit jets and each smaller principal-series restriction. Schwartz induction is the corresponding quotient of a nuclear tensor product. Thus every finite stage satisfies the stated hypotheses, including after induction in stages.

On algebraic tensors the projective seminorm for such a pullback is the pullback of the corresponding projective seminorm on \(F_j\otimes E\): indeed, applying the quotient map to a finite tensor decomposition gives one inequality, and lifting each term of a decomposition with arbitrarily small seminorm error gives the reverse inequality, since the kernel tensors have zero pullback seminorm. Thus the completed tensor product embeds topologically in \(\varprojlim_j(F_j\widehat\otimes E)\), with closed image by completeness. The image projects onto each stage by strict tensor exactness \cite[Lemma A.3]{CasselmanHechtMilicic}; since the stages are nested, it is dense, and therefore equals the limit. The same exactness identifies the successive graded pieces, and allows finite successive extensions.

Finite exterior powers and compact averaging then give relative chain complexes commuting with these limits and having surjective transition maps in each degree. For any such system of complexes \(C_{j,\bullet}\), the map from the homology of the limit to the limit of the homologies in degree \(i\geqslant0\) is surjective: choose representatives of a compatible family of classes successively, lifting a boundary correction from degree \(i+1\) at the previous stage so that the cycles agree. If \(H_{i+1}(C_{j,\bullet})=0\) at every stage, the map is also injective. Indeed, for a compatible cycle that is a boundary at every stage, choose primitives successively. The difference of a new primitive's projection and the old primitive is an \((i+1)\)-cycle; write it as a boundary and lift its degree-\((i+2)\) primitive to correct the new primitive. These compatible primitives show that the original cycle is a boundary in the limit. This argument does not presume closed boundaries.

Before taking \(H\)-coinvariants for Schwartz induction, \(\mathcal S(G)\widehat\otimes E\otimes\delta_H^{-1}\) \cite[Proposition 6.5]{ChenSun} is relatively projective over \(H\) \cite[Proposition 5.2 and its remark]{ChenSun} for full and quotient coefficients. Its first homology vanishes by relative projectivity, and its zeroth homology is a Hausdorff quotient \cite[Theorem 5.9]{ChenSun}, hence nuclear for nuclear \(E\). The preceding limit comparison gives an algebraic bijection on zeroth homology. Its target is an inverse limit of Fr\'echet spaces; continuity and injectivity imply that the source boundaries are closed. The comparison is therefore topological by open mapping. Exactness \cite[Proposition 7.1]{ChenSun} gives preservation of complete filtrations. Every terminal layer other than the surviving open term has zero homology. Apply the long exact sequence and the complete-limit argument at each level, working back up the finite-depth recursion. Thus the inclusion of the surviving subrepresentation induces an isomorphism on degree-zero homology after tensoring with \(\pi\). This is topological by the open mapping argument in Section~\ref{sec:standard}.

In the surviving subgroup \(N\rtimes(N_r\times\operatorname U(W))=S_V\), the character \(\vartheta_r\) is \(\overline{\psi_U}\): with the reversed basis, the entry \(n_{r-i,r-i+1}\) is the coefficient of \(z_{i+1}\) in \(uz_i\), so \(q_V(z_{-i-1},uz_i)=-\overline{n_{r-i,r-i+1}}\). This is the chosen \(\Psi\) in the Fourier transforms above. The mixed-model quotient at \(e_r\) is the conjugate Jacobi representation on the innermost hyperbolic plane, as in \cite[Lemma 2.2]{XueFJ}. All GL determinant and modulus twists introduced by induction are trivial on \(N_r\), and the original residual Weil representation and \(\sigma\) are retained. The subgroup \(S_V\) is unimodular: the radical is unipotent and the determinant of the real action of \(\operatorname U(W)\) on its Lie algebra has absolute value one (a positive real character of this connected reductive group is trivial, since its center is compact). Thus induction in stages and Schwartz Frobenius reciprocity \cite[Proposition 7.2, Theorem 6.8 and following remark]{ChenSun} identify the surviving Hom space with the period defining \(m(\pi,\sigma)\). For \(W=0\) the residual Weil space is the one-dimensional central character. This proves the claimed equality for \(\mu_0\) with the auxiliary complex exponents, subject to the stated exclusions.

The vacuum weights \cite[Lemma 7.10]{Ichino} give the twist \(\det^{-k}\) of the conjugate Weil representation, also on the residual group. Apply the argument to \(\sigma\otimes\det^{-k}\), then twist the enlarged induction by \(\det^k\). The Levi determinant is \(\det(a)/\overline{\det(a)}\cdot\det(h)\), giving \eqref{eq:codimension-reduction}. Baire's theorem allows \(s_j=it_j\) off the zero sets, with nonzero \(t_j\), distinct absolute values and no old imaginary radial exponents up to sign: a nonzero complex polynomial cannot vanish on an open subset of \(i\mathbb R^r\).

For a standard module \(\sigma\), the right side of \eqref{eq:codimension-reduction} adds the unitary pairs \(\gamma_j\oplus(\gamma_j^c)^{-1}\) to its tempered parameter. Ratios with the old positive-exponent characters have nonreal radial exponents, so the two orders of each two-character induction are isomorphic \cite[Theorem 1.1(iv), \(n=2\), and Corollary 1.3]{Gourevitch}. Move the new characters into the tempered factor by induction in stages. They are not conjugate-self-dual because their imaginary exponents are nonzero, so adjoining them to the induction in \cite[(3.2)]{Ichino} preserves irreducibility and temperedness \cite[Lemma 3.2]{Ichino}. The new pairs add hyperbolic planes and no component-group generators, preserving the tempered labels. For irreducible unitarizable \(\sigma\), exact induction gives a unitarizable quotient of the enlarged standard module. Its Harish--Chandra submodules have invariant orthogonal complements by finite-dimensional compact isotypic spaces and skew-symmetry of the real Lie algebra action. By Casselman--Wallach equivalence the induction is semisimple, hence is the unique irreducible quotient of multiplicity one.

\subsubsection{Uniqueness and labels}
\begin{lemma}\label{lem:labels}
For two Langlands parameters in dimensions differing by a nonnegative even integer, the sum of the dimensions of the
Fourier--Jacobi period spaces on their standard modules over
relevant pairs of pure forms is at most one. If this sum is
nonzero, the labels of the Langlands quotients of the contributing
standard modules are the root-number characters in
Theorem~\ref{thm:classification}, with the two Langlands parameters
in place of \(\phi_A,\phi_B\).
\end{lemma}

\begin{proof}
By \eqref{eq:codimension-reduction}, including the correspondence of labels and signatures just proved, it suffices to treat equal rank. If both modules are tempered the assertion follows from \cite[Theorem 1.1]{XueFJ}; for two zero groups it is immediate. Otherwise choose a positive real exponent \(u\) maximal among both standard modules. By interchanging the factors if necessary, write the first as \(\chi\nu^u\rtimes M_0\), where \(\chi\) is unitary and \(M_0\) is the standard module after removing this character. Equal real exponents can be reordered, since the corresponding unitary principal series of a complex general linear group is irreducible \cite[Lemma 5.2.6]{PaulI}. Write \(S\) for the other standard module.

Use the mixed model for the conjugate Weil representation and the parabolic stabilizing an isotropic line. As in \cite[Proof of Proposition 4.1, pp.~32--33]{XueFJ}, the closed quotient has a complete Taylor filtration. Its degree-\(j\) quotient is a finite direct sum of normalized inductions from characters with real exponent \(u+(j+1)/2\) and residual coefficient \(M_0\widehat{\otimes}\overline{S_0}\), where \(S_0\) is the residual Weil space restricted to the smaller unitary group. Complex conjugation changes angular characters but not the modulus power. The residual coefficient is smooth Fr\'echet of moderate growth. Since \(u+(j+1)/2>u\), none of these terms admits an invariant bilinear pairing with \(S\), by \cite[Lemma 3.2]{FanBessel}. Apply the lemma using the Hermitian form \(-iq\); its strict-inequality case uses neither the Bessel criterion nor a standard-module multiplicity formula. By the inverse-limit topology and nuclear tensor exactness, continuous functionals on the Taylor quotient tensored with \(S\) factor through finite jets. Graded vanishing thus gives injectivity of restriction to the open part. By \cite[Lemma 2.2 and the proof of Proposition 4.1]{XueFJ}, induction in stages and Schwartz Frobenius reciprocity identify the open periods with those on \((S,M_0)\) in codimension two; the determinant twist for general \(\mu\) restricts to the same twist on the residual unitary group. Hence
\[
 m(\chi\nu^u\rtimes M_0,S)\leqslant m(S,M_0).
\]

Apply \eqref{eq:codimension-reduction} to \((S,M_0)\) with one unitary character in general position. This restores equal rank and replaces the deleted positive-exponent pair by a unitary pair without a component-group generator. The argument above for standard modules shows that the new representation is the corresponding standard module, with the same label and original signature. Choose the auxiliary character commonly for all pairs in the finite packets. Labels are unchanged and signature changes reversible, so distinct pairs remain distinct. The sum cannot decrease, while the number of positive inducing characters decreases by one. Iteration ends with two tempered parameters. The argument applies also when a residual space is zero, by the zero-dimensional case of the induction identity. In that case the period on the split group is the Whittaker functional: the innermost Heisenberg coordinate is the central shear \(uz_{-1}=z_{-1}+t z_1\), and the other simple-root characters are nontrivial by the definition of \(\psi_U\). These are the datum of \cite[Sections 10, 12 and 17]{GGP}; its even-dimensional character on \(\mathbb C/\mathbb R\) is \(z\mapsto\psi(\operatorname{Tr}_{\mathbb C/\mathbb R}(iz))=\overline{\psi^{\mathbb C}}(z)\).

At every stage the root-number labels remain unchanged: for a conjugate-self-dual character \(\xi\) indexing a generator and a replaced or added pair from the opposite parameter put \(N=\xi\otimes\alpha\otimes\mu^{-1}\). The pair contributes \(\varepsilon(N,\overline{\psi^{\mathbb C}})\varepsilon((N^c)^{-1},\overline{\psi^{\mathbb C}})=1\) by \cite[Proposition 5.1(2)]{GGP}. The same holds in the other order. Tempered multiplicity one and its root-number formula now imply the assertion by the injective label correspondence through the reductions.
\end{proof}

The same dimension bound holds with the entire model
\(\overline{\nu_{\psi,\mu}}\) replaced by \(\nu_{\psi,\mu}\):
complex conjugation of standard modules preserves the positive real
inducing exponents and gives standard modules for the conjugate inducing
data. In equal rank, where \(\psi_U=1\), this is the Weil representation
without complex conjugation used below.

\section{Theta coinvariants for induction from an isotropic line}\label{sec:corankone}

We use \(\chi_V\) and \(\chi_W\) for the unitary splitting characters attached
to a Hermitian space \(V\) and a skew-Hermitian space \(W\), respectively.
Their restrictions to \(\mathbb R^\times\) are \(\operatorname{sgn}^m\) and \(\operatorname{sgn}^n\), where \(m=\dim V\), \(n=\dim W\). Put \(G_n=\operatorname{U}(W)\) and \(H_m=\operatorname{U}(V)\). Write \(T_0^{G_n,H_m}=T_0^{G_n}\) for this pair, or simply \(T_0\) when the pair is clear. Both splitting characters and \(\psi\) are understood and are retained when removing hyperbolic planes. Interchanging \(G_n,H_m\) denotes coinvariants for the same Weil representation. Ichino's exchange of roles \cite[Section 2.2, p.~7]{Ichino} uses the Hermitian form \(-iq_W\) and the skew-Hermitian form \(iq_V\). We use their simultaneous negatives, \(iq_W\) and \(-iq_V\), so the signatures are reversed as well. Simultaneous negation preserves the tensor symplectic form and compact subgroups. For signatures \((p,q),(r,s)\) and angular exponents \(b,c\), the vacuum weights are \((r-s+c)/2,(s-r+c)/2\) on the source blocks and \((p-q+b)/2,(q-p+b)/2\) on the target blocks \cite[Lemma 7.10]{Ichino}. Negation exchanges the entries along with the blocks, preserving the vacuum character in the common Fock model. Since two continuous splittings differ by a determinant power, detected on a maximal compact subgroup, they are equal. This includes the determinant character on the nonzero group when the other space is zero.

Suppose \(W\) is isotropic and write \(W=W_0\perp(X\oplus X')\),
where \(X,X'\) are dual isotropic lines. Let \(P\) be the parabolic
stabilizing \(X\), with Levi \(\mathbb C^\times\times G_{n-2}\),
where \(G_{n-2}=\operatorname{U}(W_0)\). For a quasi-character \(\alpha\)
of \(\mathbb C^\times\) and a Casselman--Wallach representation \(M\)
of \(G_{n-2}\), write \(\alpha\rtimes M\) for normalized parabolic
induction. Use corresponding notation for \(H_m\) if it is isotropic,
with the smaller space \(V_0\) and group \(H_{m-2}\).

The mixed model for the Weil representation restricted to \(P\times H_m\) is \(\mathcal S(Q)\widehat{\otimes}\Omega_{n-2,m}\), where \(Q=X'\otimes_{\mathbb C}V\), \(\mathcal S(Q)\) is the space of smooth rapidly decreasing functions with all derivatives on the underlying real vector space, and \(\Omega_{n-2,m}\) is the Weil representation for \(G_{n-2}\times H_m\). The open subrepresentation uses Schwartz functions vanishing to all orders at zero (extension by zero of Schwartz functions on \(Q\setminus\{0\}\) in the sense of \cite[Section 6.1]{ChenSun}); the closed quotient consists of formal Taylor series at zero with the same Weil coefficients. Tensor each with the inflated representation \(\alpha\boxtimes M\) and the character \(\delta_P^{-1/2}\). Denote the Hausdorff coinvariants of the resulting two representations for \(P\) by \(T_{\mathrm{open}}\) and \(T_{\mathrm{closed}}\), respectively.

\begin{lemma}\label{lem:rankone}
Let \(\alpha(z)=(z/|z|)^l\nu(z)^s\), where \(l\in\mathbb Z\) and
\(\operatorname{Re}s>0\).
There is an exact sequence of degree-zero coinvariants
\begin{equation}\label{eq:rank-one-exact}
  T_{\mathrm{open}}\longrightarrow
  T_0^{G_n,H_m}(\alpha\rtimes M)
  \longrightarrow T_{\mathrm{closed}}\longrightarrow0.
\end{equation}
Here \(T_{\mathrm{open}}=0\) if \(V\) is \emph{anisotropic} (has no nonzero isotropic vector), and otherwise
\begin{equation}\label{eq:rank-one-open}
 T_{\mathrm{open}}\cong
 (\chi_W\chi_V^{-1}\alpha^c)
       \rtimes T_0^{G_{n-2},H_{m-2}}(M).
\end{equation}
If \(2s+m-n+1\notin\mathbb Z_{\leqslant0}\) (in particular if \(m\geqslant n-1\)), the closed Taylor quotient with inducing data and modular twist has zero Schwartz homology for \(P\) in every degree,
and the first arrow is an isomorphism. If \(n\geqslant m+2\) and
\(\alpha=\chi_V^{-1}\nu^{(n-m-1)/2}\), then
\[
 T_{\mathrm{closed}}\cong T_0^{G_{n-2},H_m}(M).
\]
In this last case the second arrow is an isomorphism whenever
\(T_{\mathrm{open}}=0\).
\end{lemma}

\begin{proof}
In the mixed model of \cite[Section 4.2]{PaulI}, the unsplit operator of \(a\in\mathbb C^\times\) on \(X\) is \(f(x)\mapsto\nu(a)^{m/2}f(\bar a x)\). The positive scalar subgroup belongs to the determinant-one group of the hyperbolic plane, whose Lie algebra equals its commutator algebra, so its lift from the identity agrees with the circle splitting (the difference of the Lie algebra splittings is a character). For \(|a|=1\), the pullback fixes the Gaussian and \(a\) acts on both compact directions of the hyperbolic plane. Their vacuum weights in \cite[Lemma 7.10]{Ichino} sum to the angular exponent of \(\chi_V\). Hence the full scalar factor is \(\chi_V(a)\nu(a)^{m/2}\), also for \(V=0\). The real determinant on \(X'\otimes V\) of the scalar pullback is \(|a|^{2m}\); its square root accounts for the modulus \(\nu(a)^{m/2}\). After restriction to the nonzero cone at \(x\in X'\otimes Y\), the other Schwartz coordinates removed in Paul's polarization are those of \(W_0\otimes Y'\), of real dimension \(2(n-2)\). The corresponding determinant factor for the target scalar is \(\nu(h)^{(n-2)/2}\). Removing hyperbolic planes preserves both signature differences and the splitting exponents. For either residual group the removed variables have ordinary linear pullback of real Jacobian one, fixing a compact-invariant Gaussian. The unchanged vacuum weights exclude extra residual determinant twists; the scalar for the target is consequently \(\chi_W(h)\nu(h)^{(n-2)/2}\). If a residual space is zero the indicated variables or group are absent; the remaining splitting character is still the specified one.

By Shapiro's lemma and the tensor identity \cite[Propositions 6.6, 7.4 and Theorem 7.5]{ChenSun}, the middle parabolic homology equals the homology for \(G_n\). Since \(G_n\) is unimodular, the modular factor for normalized induction is \(\delta_P^{-1/2}=\nu^{-(n-1)/2}\): positive scalars \(a\) act by \(a\) on \(2(n-2)\) real unipotent directions and by \(a^2\) on one, and angular scalars have absolute determinant one. The mixed-model space, its open subspace and closed quotient, and the inducing coefficients are nuclear Fr\'echet. Strict tensor exactness and the Hausdorff quotient argument of Section~\ref{sec:standard} give the last surjection of \eqref{eq:rank-one-exact}, with kernel the closure of the open image.

Write \(N\) for the unipotent radical of \(P\), and \(N_0\) for its central shears from \(X'\) to \(X\). For a vector group acting on Schwartz sections by phases of a smooth semialgebraic map to its real dual, whose differential is surjective along its zero set, restriction to that set gives the Hausdorff coinvariant. Indeed, restriction is onto by \cite[Proposition 8.3, \(k=0\)]{ChenSun}. Its kernel is the closed span of the coordinate multipliers, by compact cutoffs and Taylor's formula in transverse charts (division by a nonzero coordinate off the zero set). The multipliers are derivatives of the action and all group relations vanish on the zero set.

By the shear formula \cite[(4.1.2)]{PaulI}, the central Lie algebra acts by a nonzero multiple of \(q_V(x,x)\), with \(x\in Q\setminus\{0\}\cong V\setminus\{0\}\). This quadratic form has nonzero differential there. The \(N_0\)-quotient is thus the Schwartz space on the nonzero null cone with the same coefficients (zero for anisotropic \(V\), including \(V=0\)).

Fix an isotropic line \(Y\) with dual \(Y'\) and complement \(V_0\). Use Paul's polarization \cite[(4.5.1)]{PaulI}, taking his \(W^+=X\), \(W^-=X'\), \(V^+=Y\), \(V^-=Y'\) and the complements \(W_0,V_0\). His smaller position space in (4.3.5) retains \(X'\otimes Y\) and the position space for the residual oscillator on \(W_0\otimes V_0\); the second restriction removes precisely \(u\in W_0\otimes Y'\). The off-diagonal Lie algebra blocks of \(N\) are \(b:W_0\to X\) and its form-adjoint (up to sign) from \(X'\) to \(W_0\). At \(0\ne x\in X'\otimes Y\), the latter takes values in \(W_0\otimes Y\), dual to the variable \(u\), so the differentiation term from the linear change of Schwartz variables in \cite[(4.1.2)]{PaulI} vanishes. The shear quadratic is half the symplectic pairing of the infinitesimal action with the position vector: the adjoint blocks give equal terms pairing \(b^*x\) with \(u\), while \(W_0\otimes V_0\) is orthogonal to \(W_0\otimes Y\). Central shears act trivially on the cone. Since \(x\ne0\), the map \(b\mapsto b^*x\) is a real linear isomorphism onto \(W_0\otimes Y\), so all real coordinate multipliers in \(u\) occur and the second restriction imposes exactly \(u=0\). For \(W_0=0\) the off-diagonal radical and these variables are both absent. The unipotent lifts are canonical, since any difference character is invariant under positive scalars, whose Lie algebra weights on \(N\) are positive.

The maximal compact group is transitive on isotropic lines (unitary transformations in the two signature blocks act transitively on pairs of vectors of equal norm). Its local sections and a partition of unity give the second quotient globally by the same restriction argument. The two restrictions just described identify the fiber with the smaller oscillator times Schwartz functions on \(\operatorname{Isom}_{\mathbb C}({}^{c}X,Y)\), where \({}^{c}X\) is the conjugate line. The equivariance for the stabilizer of \(Y\), including triviality of its radical on this fiber, follows from Paul's restriction map \cite[(4.3.5), Lemmas 4.3.8, 4.4.6 and 4.5.2, and Theorem 4.5.3]{PaulI}. This gives unnormalized induction from that stabilizer. In a coordinate on the isomorphism space the scalars act by
\[
 (a,h)\cdot f(x)=f(h^{-1}x\bar a).
\]
Their additional factors are precisely \(\chi_V(a)\nu(a)^{m/2}\) and \(\chi_W(h)\nu(h)^{(n-2)/2}\), as checked above. Since \(N\) acts trivially on the inducing data, strict tensor exactness permits tensoring after taking its Hausdorff coinvariants.

In local trivializations over the compact variety of isotropic lines, the source Levi acts on the fibers alone. Over a base chart \(U_0\), with fiber coefficient \(L\) and its closed relation space \(R_L\), strict tensor exactness identifies the kernel of the local section map with \(\mathcal S(U_0)\widehat\otimes R_L\). By density of simple tensors this is exactly the closure of the local fiber relations, and the map is surjective. The finite trivializing cover can be shrunk and equipped with a smooth partition of unity; multiplication by cutoffs acts on the base and commutes with the source action. Applying the local identifications in these charts and gluing therefore identifies the global Hausdorff quotient, not just its individual fibers.

With \(\gamma=\chi_V\alpha\nu^{m/2-(n-1)/2}\), the source scalar
action on the Schwartz space is \(f(x)\mapsto\gamma(a)f(x\bar a)\).
Its coinvariants are one-dimensional, with quotient map (where \(d^\times x\) is multiplicative Haar measure)
\[
 f\longmapsto\int_{\mathbb C^\times}f(x)\gamma(\bar x)\,d^\times x.
\]
Multiplication by \(\gamma(\bar x)\) is a Schwartz-space automorphism (it and its inverse have polynomially bounded derivatives in \(|x|+|x|^{-1}\)); it untwists the source action. Thus the displayed integral is the translation coinvariant by \cite[Theorem 1.4]{ChenSun}. Changing variables \(x=hy\) gives the target scalar character \(\gamma^c(h)\).
Normalizing the target induction contributes \(\nu^{-(m-1)/2}\). The modulus powers cancel:
\[
 \frac m2-\frac{n-1}{2}+\frac{n-2}{2}-\frac{m-1}{2}=0.
\]
Moreover \(\chi_V^c=\chi_V^{-1}\). Taking the remaining Hausdorff \(G_{n-2}\)-coinvariants gives \eqref{eq:rank-one-open}. The inducing module is Casselman--Wallach by Section~\ref{sec:coinvariant-finite}, and therefore so is the induced open term. Its image in the middle term is closed, which proves the exactness asserted in \eqref{eq:rank-one-exact}.

For the closed term, let \(A\) be the coefficient space of formal Taylor series at zero, including the inflated inducing data and the modular twist. Its topology is the product of its homogeneous jet spaces with Weil and inducing coefficients, by Borel's lemma for Fr\'echet-valued sections \cite[Propositions 8.2--8.3]{ChenSun}. Let \(K_P\) be the product of the unit circle in \(\mathbb C^\times\) and a maximal compact subgroup of \(G_{n-2}\), and let \(\mathfrak p_P,\mathfrak k_P\) be the complexified Lie algebras of \(P,K_P\). The relative homology complex has chains \((\bigwedge^j(\mathfrak p_P/\mathfrak k_P)\otimes A)^{K_P}\), using compact averaging. Write \(h_0\) for the infinitesimal generator of the positive scalars \(a=e^t\) on \(X\).

The scalar action on the degree-\(k\) Taylor coefficient is \(a^{2s+m-n+1+k}\). On the exterior powers of \(\mathfrak p_P/\mathfrak k_P\), the Levi directions have eigenvalue zero for \(h_0\) and the unipotent directions have eigenvalues \(1,2\) as above. Thus the diagonal action on the chain complex has eigenvalues for \(h_0\) of the form
\begin{equation}\label{eq:closed-weight}
 2s+m-n+1+k+w,
\end{equation}
where \(w\geqslant0\) is a sum of unipotent exterior weights, positive whenever a unipotent direction occurs. The chain complex is a product of the resulting weight spaces, since each weight involves only finitely many jet degrees and exterior weights. Its differential \(d\) commutes with \(h_0\). The Chevalley--Eilenberg differential gives the identity \(d(h_0\wedge-)+h_0\wedge d=h_0\cdot-\) for the diagonal action; wedging with \(h_0\) is well-defined on relative chains because \(h_0\) commutes with \(K_P\). On each nonzero weight, division of this wedge operator by the eigenvalue contracts the complex. The product of these contractions is a continuous contraction on the nonzero weight part of the full complex.

If \(2s+m-n+1\notin\mathbb Z_{\leqslant0}\), all eigenvalues \eqref{eq:closed-weight} are nonzero. In the boundary case of the lemma the weights are \(k+w\). Only the zero jet with no unipotent exterior directions has weight zero. Its subcomplex is the relative complex of the Levi, with trivial scalar character on \(\mathbb C^\times\), by the specified value of \(\alpha\). The Hausdorff quotient of its degree-zero homology is \(T_0^{G_{n-2},H_m}(M)\). This proves the closed-term calculation without asserting vanishing of the higher homology of the zero jet. When the closed complex is acyclic, the algebraic degree-zero map from the open to the middle term is bijective by the long exact sequence of \cite[Corollary 7.8]{ChenSun}; it is topological by the degree-zero argument in Section~\ref{sec:standard}, even before taking Hausdorff quotients. In the boundary case with zero open Hausdorff coinvariant, the already proved exact sequence gives the second isomorphism. All these maps preserve the commuting partner action. Cf.~\cite[Lemma 7.1]{GengXue} for higher homology.
\end{proof}

\section{Infinitesimal-character constraints on theta lifting}\label{sec:central}

We use the following matrix-operator conventions in the next two sections. In the formulas below, matrix indices range over the indicated row and column dimensions, and \(S\) and \(T\) are elements of the complexified source and target Lie algebras.
For a source group of dimension \(N\) and a partner of dimension
\(M\), use a matrix \(X=(x_{ij})\) of size \(N\) by \(M\)
and the dual matrix of operators \(\partial=(\partial_{ij})\).
They generate the \emph{Weyl algebra}, the unital associative algebra with the following relations: the \(x_{ij}\) commute pairwise, as do the \(\partial_{ij}\), and \([\,\partial_{ij},x_{kl}\,]=\delta_{ik}\delta_{jl}\), with the Kronecker delta \(\delta_{ik}\).
Let the splitting character of the partner be \(\chi_x\) with
\(2x=c\in\mathbb Z\). The source Lie algebra action is
\[
 D_l(S)=-\sum_{i,j,k}S_{ij}x_{jk}\partial_{ik}
                  +\frac{c-M}{2}\operatorname{tr}S.
\]
The quadratic part implements the dual row action on the Weyl generators. The difference of two such Weyl actions is scalar (the Weyl center is scalar), hence a Lie algebra character fixed by the Fock vacuum. In signatures
\((p,q)\) and \((r,s)\), \(M=r+s\), the positive and negative source
rows have vacuum weights \((r-s+c)/2\) and \((s-r+c)/2\),
respectively, in the splitting of \cite[Lemma 7.10]{Ichino}.
These weights are obtained by using ordinary polynomial variables for opposite signature signs and applying a partial Fourier substitution for equal signs: in the latter entries replace
\(x_{ij}\) by \(-\partial/\partial t_{ij}\) and
\(\partial_{ij}\) by \(t_{ij}\).
Thus the same Weyl identity applies in every signature.
For square matrices, in the target Lie algebra after
applying the automorphism induced by \(h\mapsto{}^t h^{-1}\), we use
\[
 D_r(T)=\sum_{i,j,k}T_{ij}x_{ki}\partial_{kj}
                    +\frac{N-b}{2}\operatorname{tr}T,
\]
where the source splitting character is \(\chi_{b/2}\).
The scalar follows from the same vacuum weights on the columns,
with sign reversed by the transpose-inverse identification.
The trace twists are integral by the parity of the splitting
characters.

The same central polynomial controls the rectangular and square cases. For matrix units \(E_{ij}\) in \(\mathfrak{gl}_N(\mathbb C)\) put
\[
 \mathcal C_N(t):=\sum_{w\in\mathfrak S_N}\operatorname{sgn}(w)
 \prod_{j=1}^N\bigl(E_{w(j),j}+(N-j-t)\delta_{w(j),j}\bigr),
\]
where the factors are ordered by increasing column \(j\). This is the \emph{Capelli polynomial}, central in the enveloping algebra for each \(t\) by \cite[Theorem 7, pp.~9--10]{UmedaCapelli}. On a highest weight vector of weight \(\zeta\), every nonidentity term has a raising operator in its rightmost moved column, with only diagonal operators to its right. Thus its eigenvalue is \(\prod_{i=1}^N(\zeta_i+N-i-t)\). A polynomial vanishing on all dominant integral highest weights is zero: one may let their successive gaps and last coordinate range independently over nonnegative integers. In shifted Harish--Chandra coordinates \(u_i=\zeta_i+(\rho_N)_i\), its polynomial is \(\prod_{i=1}^N(u_i+(N-1)/2-t)\). We use this family below with the ordinary row action \(\ell_{ij}=\sum_k x_{ik}\partial_{jk}\), which is the column action of \cite[(1.1)--(1.2)]{UmedaCapelli} after transposing the coordinate matrix. The resulting identities hold in the abstract Weyl algebra, not only on a particular choice of Fock variables.

\begin{lemma}\label{lem:central}
Suppose the source dimension is \(N\), the partner dimension is \(M\),
and \(N>M\). Write \(\chi_V(z)=(z/|z|)^c\).
If \(E\) is a Casselman--Wallach representation of the source with
a scalar infinitesimal character and
\(T_0^{G_N,H_M}(E^\vee)\ne0\), the multiset
of its Harish--Chandra coordinates contains
\[
                 c/2+\rho_{N-M}.
\]
Here the scalar is added to every entry of the sequence.
\end{lemma}

\begin{proof}
The rectangular Capelli identities give the vanishing directly. Write \(t^{\underline k}=t(t-1)\cdots(t-k+1)\), with \(t^{\underline0}=1\). In the falling-factorial expansion \(\mathcal C_N(t)=\sum_{k=0}^N(-1)^kt^{\underline k}C_{N-k}\), the image of \(C_j\) under the row action is a sum of products of a \(j\)-rowed minor of \(X\) and the corresponding differential minor; see \cite[Proposition 4 and Theorem 5, pp.~7--8]{UmedaCapelli}, with the coordinate matrix transposed. If \(j>M\), no such minors exist, so the image vanishes. Hence the image of \(\mathcal C_N(t)\) is divisible, as an operator-valued polynomial, by \(t^{\underline{N-M}}\). In particular it is zero at \(t=0,1,\ldots,N-M-1\). For \(M=0\) the same conclusion follows directly from the diagonal determinant with \(\ell=0\).

The source action \(D_l\) differs from the row action by the negative-transpose automorphism and the trace shift \((c-M)/2\). These transform the unordered shifted coordinates by negation and the scalar shift; thus, up to the nonzero sign \((-1)^N\), the central polynomial just shown to vanish in the oscillator has source Harish--Chandra polynomial \(\prod_{i=1}^{N}(\lambda_i-c/2-(N-M-1)/2+t)\). As \(t\) takes the indicated integer values, the constants subtracted from \(\lambda_i\) are exactly the entries of \(c/2+\rho_{N-M}\). Denote the corresponding central elements with polynomials \(\prod_i(\lambda_i-c/2-u)\), \(u\in\rho_{N-M}\), by \(z_u\). The preceding annihilation is a Weyl algebra identity: a normally ordered differential operator annihilating all polynomials is zero, by testing monomials centered at each point. The partial Fourier substitution preserves the identity, and density of Fock polynomials extends the annihilation by \(z_u\) to the smooth oscillator. For the general center correspondence, see \cite[Theorem 1.19]{PrzebindaIC}.

On the Hausdorff diagonal coinvariants a central source element acting on the Weil representation acts also by its antipode on \(E^\vee\). This follows from the balancing relations \(Xv\otimes w=-v\otimes Xw\). The antipode of \(z_u\) acts on \(E^\vee\) by the scalar of \(z_u\) on \(E\), which must therefore be zero. Since the entries \(u\) are distinct, these vanishing polynomials imply the claimed multiset containment.
\end{proof}

\section{Irreducibility of full theta lifts in equal rank}\label{sec:equal}

\begin{proposition}\label{prop:equal}
Let the source have signature \((p,q)\) and the partner signature
\((q,p)\), both of dimension \(n=p+q\). Write the partner splitting
character as \((z/|z|)^c\). Let \(E\) be irreducible with
Harish--Chandra coordinates \(\lambda_1,\ldots,\lambda_n\).
Assume that
\[
              \lambda_i-c/2\notin\tfrac12+\mathbb Z_{\geqslant0}
                       \quad\text{for every }i.
\]
Then the full theta lift of \(E\), if nonzero, is irreducible.
\end{proposition}

\begin{proof}
The case \(n=0\) is trivial. We give an algebraic calculation for
\(n>0\) and then pass to smooth coinvariants.

\emph{Localization.} Use the square-matrix Weyl algebra of Section~\ref{sec:central}.
Remove the two scalar trace terms by integral determinant twists.
Write \(a=(c-n)/2\), \(\widetilde E=E\otimes\det^{-a}\). Put \(K=\operatorname U(p)\times\operatorname U(q)\) and let \(E_0=(\widetilde E^\vee)_{K\text{-fin}}\) be the Harish--Chandra module of the smooth contragredient.
The untwisted source action on the Fock polynomial space
\(\mathcal F\) is \(D_l(S)=-\sum S_{ij}x_{jk}\partial_{ik}\).
Let \(\Delta=\det X\), \(D=\det\partial\) be elements of the Weyl algebra. Before the partial Fourier substitution, \(\Delta\) acts by multiplication; after substitution it denotes the corresponding differential operator. The operators \(\Delta,D\) have opposite determinant weights under the two commuting Lie algebras.
Writing \(\det_l\) and \(\det_r\) for the determinant characters of the left and right matrix actions, put \(\mathcal F_j=\mathcal F\otimes\det_l^j\otimes\det_r^{-j}\).
Thus \(\Delta:\mathcal F_j\longrightarrow\mathcal F_{j+1}\)
and \(D:\mathcal F_{j+1}\longrightarrow\mathcal F_j\) are
equivariant maps for the two actions.

In the square case, \cite[Corollary 3, p.~5]{UmedaCapelli} identifies \(\Delta D\) with the image of \(\mathcal C_n(0)\) under \(E_{ij}\mapsto\ell_{ij}\). Also \(\ell_{ij}\Delta=\Delta(\ell_{ij}+\delta_{ij})\), by differentiation of the determinant. Commuting \(\Delta\) through the column-ordered polynomial and canceling it in the Weyl algebra (a domain, since its associated graded algebra for the total-degree filtration is a polynomial ring) identifies \(D\Delta\) with the image of \(\mathcal C_n(-1)\). Thus the two operators have the central polynomials already calculated in Section~\ref{sec:central}, with \(t=0\) and \(t=-1\), respectively. The former is \(\prod_i(u_i+(n-1)/2)\), and the latter is obtained by shifting each \(u_i\) by one.

The source action on \(\mathcal F_j\) is \(D_l(S)+j\operatorname{tr}S\), with
\(D_l(E_{ij})=-\ell_{ji}\). On the algebraic \((\mathfrak g,K)\)-coinvariants of \(\mathcal F_j\otimes E_0\), the quotient by the infinitesimal and compact-group differences for the diagonal action, moving central elements across the tensor product by the antipode gives the infinitesimal character of \(\widetilde E\) for this twisted action. Subtracting the twist \(j\) and applying the negative-transpose Lie algebra automorphism negates the shifted Harish--Chandra coordinates up to permutation. Thus the central polynomials in \(\ell\) act with the unordered evaluation coordinates \(-\lambda_i+a+j\). For \(D\Delta\) on stage \(j\) use the shift by \(1\); for \(\Delta D\) on stage \(j+1\) use the coordinates \(-\lambda_i+a+j+1\) without that shift. The two compositions act by the same scalar
\begin{equation}\label{eq:capelli-scalar}
           \prod_{i=1}^n(c/2+\tfrac12+j-\lambda_i).
\end{equation}
Our hypothesis makes \eqref{eq:capelli-scalar} nonzero for all \(j\geqslant0\).
Hence the transition operator \(\Delta\) induces an isomorphism on the coinvariant spaces at consecutive stages. Algebraic coinvariants commute with this direct limit: every vector and every finite sum of diagonal relations can be represented at a common finite stage. Here the direct limit identifies two stage vectors precisely when their images agree in some later stage. We realize the direct limit of the modules \(\mathcal F_j\) below, rather than presupposing a localization of a noncommutative algebra.

\emph{The localized module.} Reorder the columns of \(X\) and the corresponding columns of \(\partial\) so that the diagonal blocks of sizes \(p\) and \(q\) act by multiplication. This changes \(\Delta,D\) by the same sign and relabels target matrix units, without changing the compositions or direct limit up to isomorphism. Write
\[
 X=\begin{pmatrix} A & B\\ C & D_0\end{pmatrix}.
\]
For the off-diagonal entries use polynomial variables \(t_{ij}\)
with
\(x_{ij}=-\partial/\partial t_{ij}\), \(\partial_{ij}=t_{ij}\).
The diagonal entries act as multiplication and their
derivatives as differentiation. Thus
\(\mathcal F=\mathbb C[A,D_0,t]v_0\), where \(v_0\) is the constant
vacuum. Set \(P=\det A\det D_0\), with the determinant of a matrix of size zero taken to be one.
The differential operator \(\Delta\) equals \(P+R\), where
\(R\) commutes with \(P\) and lowers total \(t\)-degree by
at least two. Every non-block-diagonal determinant term uses both off-diagonal blocks.
It follows that on
\[
       \mathbb C[A,D_0,P^{-1},t]v_0
\]
the inverse of \(\Delta\) is
\(P^{-1}\sum_{j\geqslant0}(-P^{-1}R)^j\), a sum finite on each vector.
Thus \(\Delta\) is injective on \(\mathcal F\). Both actions preserve this space, since differentiation preserves functions with denominators powers of \(P\). The map from stage \(j\) into this space is \(v\mapsto\Delta^{-j}v\). Commuting the actions past \(\Delta^{-j}\) gives precisely the two twists defining \(\mathcal F_j\); compact equivariance follows from connectedness and the integrated block actions. These maps agree on transitions and exhaust the space: for a polynomial \(f\) of total \(t\)-degree \(d\) and an integer \(h\geqslant0\), put \(e=\lfloor d/2\rfloor\). Since \(R^{e+1}f=0\) and \(R\) commutes with \(P\), the binomial expansion of \(\Delta^{h+e}(P^{-h}f)\) has only terms with nonnegative powers of \(P\); it belongs to \(\mathcal F\). We write \(\mathcal F[\Delta^{-1}]\) for this direct limit.

Put \(K_{\mathbb C}=\operatorname{GL}_p(\mathbb C)\times
\operatorname{GL}_q(\mathbb C)\).
Its ring of \emph{regular functions} is \(\mathcal O(K_{\mathbb C})=\mathbb C[A,D_0,P^{-1}]\).
The vector
\[
           v_K=(\det A)^q(\det D_0)^p v_0
\]
is invariant under both compact actions after the trace
twists have been removed. To check this, for a block-diagonal
matrix \(S\) with blocks \(S_p,S_q\) the source operator
on \(v_0\) has weight \(q\operatorname{tr}S_p+
p\operatorname{tr}S_q\), since each off-diagonal operator
\(x_{ij}\partial_{ij}\) acts by \(-1\) on \(v_0\).
The determinant factors cancel this weight exactly.
The analogous right weight is its negative, so it too is
cancelled. For block-diagonal \(S,T\), the two actions on
\(fv_K\) are therefore, respectively,
\[
 -\left.\frac{d}{dt}f(e^{tS}k)\right|_{t=0}v_K,
 \qquad
 \left.\frac{d}{dt}f(ke^{tT})\right|_{t=0}v_K,
 \quad k=\operatorname{diag}(A,D_0).
\]
They integrate to the left and right translations on regular
functions: the compact blocks are connected and both
integrated representations agree at the identity and have
these differentials. Here the target is in the transpose-inverse
coordinates of Section~\ref{sec:central}. Undoing that automorphism
and the integral determinant twists transports the same
Harish--Chandra module to the original target.

Decompose the complexified source Lie algebra as
\(\mathfrak g=\mathfrak k\oplus\mathfrak p\) into
block-diagonal and off-diagonal matrices.
For \(S\in\mathfrak p\) the leading part of \(D_l(S)\)
in the \(t\)-degree filtration is multiplication by
\[
 -\sum (Sk)_{ij}t_{ij},\qquad k=\operatorname{diag}(A,D_0).
\]
All the other terms lower \(t\)-degree.
As \(k\) is invertible, the resulting linear change of the
off-diagonal variables is invertible over
\(\mathcal O(K_{\mathbb C})\). Order a basis of \(\mathfrak g\) with the off-diagonal basis before the block-diagonal basis. By the Poincar\'e--Birkhoff--Witt theorem
\cite[Theorem 3.8]{KnappLie}, the enveloping algebra is free as a right \(U(\mathfrak k)\)-module on ordered monomials in the off-diagonal basis. Give such a monomial its length as filtration degree, with the coefficient functions in degree zero. The following map is an isomorphism, as comparison of the associated graded modules shows:
\begin{equation}\label{eq:localized-module}
 U(\mathfrak g)\otimes_{U(\mathfrak k)}\mathcal O(K_{\mathbb C})
       \longrightarrow \mathcal F[\Delta^{-1}],
       \qquad u\otimes f\longmapsto D_l(u)(fv_K).
\end{equation}
The map is well defined over \(U(\mathfrak k)\) by the degree-zero source action, and respects the source \(K\)-action (the adjoint action on the enveloping-algebra factor and left translation on the function factor). The associated graded map is the symmetric algebra of this invertible linear change. Exhaustive, bounded-below filtrations give bijectivity.

\emph{The action of the partner group.} By \eqref{eq:localized-module},
diagonal source coinvariants of the localized module
tensored with \(E_0\) are
\((\mathcal O(K_{\mathbb C})\otimes E_0)_K\). Explicitly, send the class of \(u\otimes f\otimes v\) to that of \(f\otimes \mathsf S(u)v\), where \(\mathsf S\) is the antipode defined in Section~\ref{sec:standard}. For \(X\in\mathfrak k\), the balancing relation \(uX\otimes f=u\otimes Xf\) is respected because \(\mathsf S(uX)=-X\mathsf S(u)\) and the differentiated diagonal compact-group relations vanish in the target. The same formula kills the diagonal \(\mathfrak g\)-relations and respects the diagonal \(K\)-relations. Its inverse sends the class of \(f\otimes v\) to that of \(1\otimes f\otimes v\). Each finite-dimensional \(K\)-submodule of \(E_0\) extends
algebraically to \(K_{\mathbb C}\) by highest-weight theory (determinant
twists of polynomial modules). Thus on regular functions with values
in such submodules the invertible substitution
\(F(k)\mapsto E_0(k^{-1})F(k)\) turns the diagonal left action into left
translation, whose coinvariants are constants by compact averaging.
This gives the isomorphism
\[
   [fv_K\otimes v]\longmapsto
                \int_K f(k)E_0(k^{-1})v\,dk,
\]
where Haar measure has mass one.
Right invariance of Haar measure shows that this integral intertwines right translation \(f(kh)\) with \(E_0(h)\). For \(T\in\mathfrak p\),
choose a basis \(S_\gamma\) of \(\mathfrak p\)
and write \(kTk^{-1}=\sum_\gamma a_\gamma(k)S_\gamma\).
On a degree-zero vector one has the \emph{exact} equality
\[
 D_r(T)(fv_K)=-\sum_\gamma D_l(S_\gamma)(a_\gamma fv_K).
\]
In fact the right side has multiplication term
\(\sum_{ij}(kT)_{ij}t_{ij}fv_K\). Every remaining
term has an off-diagonal derivative on a degree-zero
coefficient and is zero. The same multiplication term
is precisely the right-action term. Moving \(D_l(S_\gamma)\)
across the coinvariant and using the compact integral
now gives
\[
 \int_K f(k)E_0(k^{-1})\,dE_0(kTk^{-1})v\,dk
 =dE_0(T)\int_K f(k)E_0(k^{-1})v\,dk.
\]
The target module is therefore \(E_0\) in the transpose-inverse, determinant-twisted coordinates; undoing these identifications preserves irreducibility.

The Fock polynomials and the Harish--Chandra vectors of \(E^\vee\) are dense in their smooth realizations by compact averaging. Their algebraic tensor product therefore maps densely into the smooth Hausdorff coinvariant, killing the diagonal Lie algebra and compact-group relations. By the compact averaging argument of Section~\ref{sec:standard}, the smooth coinvariant globalizes a quotient of the computed irreducible Harish--Chandra module. It is either zero or irreducible.
\end{proof}

\section{Stable-range theta lifts and transfer of periods}\label{sec:stable}
\subsection{Langlands parameters and reverse full lifts}\label{sec:stable-separation}

Let \(J\) be an irreducible unitarizable representation of a
skew-Hermitian unitary group \(G_n\) of signature \((p,q)\).
Write its standard module as \(M_J=\alpha_1\times\cdots\times\alpha_k\rtimes E\), with the characters and indices as in Section~\ref{sec:standard-data}. All tempered factors, including the conjugate-dual pairs at exponent zero, are retained in \(E\).

Choose a Hermitian partner \(H_{n+L}\) of signature
\((q+\lfloor L/2\rfloor,p+\lfloor L/2\rfloor)\) when \(L\) is even;
when \(L\) is odd add a line of either prescribed sign to
these dimensions. Assume \(L\) is large enough that both entries of the signature
of the Hermitian partner are at least \(n\), which is precisely
the condition for the stable range with \(G_n\) as the smaller
member \cite[Section 2.1, Table 1, p.~185]{LokeMa}.
Put \(\kappa=\chi_W\chi_V^{-1}\) and write \(\chi_V=\chi_{c/2}\). Require \(c/2>\operatorname{Re}u+(L-1)/2\) for every Harish--Chandra coordinate \(u\) of \(J\). Writing \(\chi_W(z)=(z/|z|)^b\), every coordinate of the parameter twisted by \(\kappa\) then has real part less than \(b/2-(L-1)/2\), the smallest coordinate of the added block. The exponent \(c\) may be chosen in its parity class simultaneously
for a finite family of representations.

\begin{proposition}\label{prop:stable}
The full lift \(\Theta(J)\) is irreducible and unitarizable. Its Langlands parameter is
\begin{equation}\label{eq:stable-parameter}
 \phi_{\Theta(J)}
   =\phi_J\otimes\kappa
       \oplus\bigoplus_{j=0}^{L-1}\chi_W\nu^{(L-1)/2-j}.
\end{equation}
If \(L\) is even, there is moreover a surjection
\begin{equation}\label{eq:reverse-surjection}
               M_J\twoheadrightarrow
                 T_0^{H_{n+L},G_n}(\Theta(J)^\vee).
\end{equation}
\end{proposition}

\begin{proof}
If \(n=0\), the source representation is trivial. The tensor
symplectic space is zero; the target Weil representation is the
character \(\det^{b/2}\), as is seen from the target vacuum weight
in Section~\ref{sec:central}. Here \(b\) is even. For this quasi-split target, the trivial representation is the Langlands
quotient of the normalized induction from the positive square root
of the minimal-parabolic modular character. Indeed integration of
sections transforming by the modular character gives the quotient
to the trivial representation. The successive rank-one modulus
factors are \(\nu^{(L-1)/2},\nu^{(L-3)/2},\ldots\) down to the last
strictly positive exponent (Section~\ref{sec:corankone}), with a
trivial residual representation in dimension zero or one. Twisting
by \(\det^{b/2}\) multiplies each parameter entry by \(\chi_W\),
which gives \eqref{eq:stable-parameter}, including the middle entry
in odd dimension. The reverse coinvariant in even dimension is
one-dimensional, so \eqref{eq:reverse-surjection} also holds.
Henceforth assume \(n>0\).

Let \(G=G_n\), and let \(\widetilde G\) be the pullback of the metaplectic double cover.
A representation of \(\widetilde G\) is \emph{genuine} if the nontrivial
element of the kernel of \(\widetilde G\to G\) acts by \(-1\) (cf.~\cite[Section 1]{PaulII}).
In the circle cover, obtained by extending the central kernel \(\{1,-1\}\)
to the unit circle, a double-cover element \(t\) above \(g\in G\) has
the form \(z(t)s_G(g)\), where \(s_G\) is the splitting of
\cite[Section 4.1]{Ichino}. Centrality of the kernel and multiplicativity
of \(s_G\) make \(z\) a unitary character. The genuine representation
corresponding to \(J\) is \(t\mapsto z(t)J(g)\).
The circle acts on the Weil representation by scalars, so the character
\(z\) cancels against its inverse on the contragredient in the source
coinvariants. Removing the analogous character on the target identifies
the two lifts, preserving irreducibility and unitarizability.

In the genuine Fock model \(\mathcal Y\), let \(J_K\) be the Harish--Chandra module of the genuine source and \(\widetilde K\) the inverse image of a maximal compact subgroup. Its restricted dual globalizes to the smooth contragredient. By the maximal-isotypic-quotient argument of Section~\ref{sec:standard} (cf.~\cite[Section 1.1]{LokeMa}), the algebraic full lift is
\[
 \Theta_{\rm alg}(J_K)=
       (\mathcal Y\otimes J_K^\vee)_{(\mathfrak g,\widetilde K)},
\]
with diagonal Lie algebra and compact-group relations. Theorem A of \cite[p.~180]{LokeMa} applies: its excluded pair is symplectic--orthogonal, not unitary. Complex conjugation gives the same result for a conjugate oscillator. By density and compact averaging (Proposition~\ref{prop:equal}), the smooth full lift is zero or globalizes this irreducible unitarizable module. Nonvanishing follows below.

Put \(\epsilon=L\bmod2\).
We first describe a small lift of \(E\) to a group of dimension
\(n-2k+\epsilon\), with reversed signature and, for
\(\epsilon=1\), the prescribed additional line. Its
splitting characters are still \(\chi_V,\chi_W\).
The local equal- and almost-equal-rank formulas of
Paul \cite[Definition 5.2.2, (5.2.4a) and Theorem 6.1]{PaulI} and \cite[Theorem 3.4(c)]{PaulII},
in the splitting convention of \cite[Section 4.1]{Ichino},
give a nonzero tempered representation \(E'\)
with parameter
\[
       \phi_{E'}=\phi_E\otimes\kappa\oplus
                      \begin{cases}0&\epsilon=0,\\
                      \chi_W&\epsilon=1.\end{cases}
\]
In Paul's genuine normalization one subtracts the half
angular exponent of the partner splitting character from the
source Harish--Chandra coordinates, and adds the half exponent
of the source splitting character on converting the output back.
Thus a coordinate \(u\) is first replaced by \(u-c/2\), then read on the target as \(u-c/2+b/2\), while an added zero is read as \(b/2\). A unitary general linear character undergoes the same angular shifts, with its radial exponent unchanged. These are the character substitutions in the genuine model of \cite[Section 4.1 and Lemma 7.10]{Ichino}.
Write the tempered representation \(E\) in the form of
\cite[Section 3.4, (3.2)]{Ichino}, with unitary general linear
characters and a (limit of) discrete series representation
parametrized as in \cite[Section 3.3]{Ichino}.
All relative coordinates of this latter representation are strictly negative by separation. In Paul's equal-rank
formula positive coordinates retain their signature block and negative
coordinates switch blocks; hence here the signature blocks are interchanged. In the almost-equal
case the relative parameter has no zero coordinate, and
Theorem 3.4(c) places one new zero coordinate in either block;
this becomes the character \(\chi_W\) after untwisting.
The corresponding nonvanishing statements are also
\cite[Theorems 3.13--3.14]{Atobe}.
Paul's standard-module formulas carry the unitary general linear characters unchanged in genuine coordinates and add hyperbolic planes on both sides. Untwisting multiplies them by \(\kappa\); the tempered induction is irreducible by \cite[Lemma 3.2]{Ichino}. Thus all exponent-zero conjugate-dual pairs are retained.
If the tempered inducing representation is on the zero-dimensional group, the formula is simply
the Weil representation on the zero-dimensional symplectic space, and, for \(\epsilon=1\),
the character of the added line given by the splitting.
One can in particular take \(\chi_W=1\) when \(n\) is even;
other \(\chi_W\) follow by the corresponding determinant twist.

Consider now the standard module \(S\) on \(H_{n+L}\)
whose Langlands quotient has the \emph{dual} of the
parameter in the proposition. Its positive-exponent characters
consist of the newly added characters
\[
  \chi_W^{-1}\nu^{(L-1)/2},
  \ \chi_W^{-1}\nu^{(L-3)/2},\ \ldots
\]
down to the last strictly positive exponent, and the original characters
\(\beta_i=\alpha_i^c\kappa^{-1}\).
Its tempered factor is \(E'^\vee\).
The expression for \(\beta_i\) follows by
dualizing the \emph{negative} exponent entry
\((\alpha_i^c)^{-1}\kappa\) of the augmented parameter.
For nonreal characters this distinction is essential.

Although these characters are initially arranged in decreasing
order of real exponents, the newly added characters may be moved to
the outside while keeping the relative order of the original characters.
Indeed, for an added exponent \(t\in(0,(L-1)/2]\), the ratio
\(\beta_i/(\chi_W^{-1}\nu^t)\) has powers
\[
       s_i-t+(c-l_i)/2,\qquad s_i-t-(c-l_i)/2
\]
on \(z,\bar z\), respectively. The original Harish--Chandra
coordinates of the \(i\)-th pair are \(l_i/2+s_i\) and
\(l_i/2-s_i\), the \emph{holomorphic exponents} of \(\alpha_i\) and
\((\alpha_i^c)^{-1}\). Hence the separation inequality gives
\((c-l_i)/2>(L-1)/2+\operatorname{Re}s_i\), so the first power has positive real part and the second negative real part. The irreducibility criterion
and the rank-one intertwining isomorphism for
\(\operatorname{GL}_2(\mathbb C)\)
\cite[Theorem 1.1(iv) and Corollary 1.3, with \(n=2\)]{Gourevitch} apply to each such pair.
Induction in stages for normalized parabolic induction implements the required adjacent
interchanges; it requires no irreducibility of the unitary-group
standard module as a whole.

Apply \(T_0^{H_{n+L},G_n}\) to \(S\).
At the first step the exponent of the outermost added character is
\((L-1)/2\), the dimension difference is \(L\),
and the angular character of this inducing character is the inverse of the
splitting character attached to the partner.
This is the boundary case of Lemma~\ref{lem:rankone}.
The open term is zero: it vanishes if
the partner is anisotropic. In the isotropic case the
open term involves a smaller dual pair, of dimensions
\(n+L-2\) and \(n-2\); hence the dimension difference is
still \(L\). Write \(S'\) for the inducing module remaining after removal
of the outer character. The Harish--Chandra coordinates of
\((S')^\vee\) have lost the two endpoints \(b/2\pm(L-1)/2\)
of the required sequence \(b/2+\rho_L\). By separation all original coordinates have real parts below both missing endpoints.
Lemma~\ref{lem:central} gives
\(T_0^{H_{n+L-2},G_{n-2}}(S')=0\), and hence the open term is zero. The lemma requires only a scalar infinitesimal character, not
irreducibility. The boundary formula identifies the entire degree-zero
coinvariant with the closed term, which has source dimension
\(n+L-2\) and unchanged partner dimension \(n\).

Iterate this argument with \(L-2,L-4,\ldots\).
At each step the remaining source dual has the corresponding
shorter list of added characters, and the same separation prevents an original
coordinate from supplying its removed endpoints.
Thus every strictly positive factor of the added block is removed by the
closed term. What remains has dimension difference \(\epsilon\).

Next remove the \(\beta_i\), in their original relative order.
At each step the remaining partner contains an isotropic line, since the corresponding general linear factor of
\(M_J\) has yet to be removed.
Since the dimension difference is \(\epsilon\in\{0,1\}\)
and the radial exponent has strictly positive real part, the closed term
has zero homology and the isomorphism with the open term \eqref{eq:rank-one-open} in Lemma~\ref{lem:rankone}
applies. The resulting character on the partner is
\[
                \kappa^{-1}\beta_i^c=\alpha_i.
\]
The equality uses field conjugation of characters, which
fixes the complex power of \(\nu\); it holds also for nonreal
characters. After removing all these characters, the remaining theta coinvariant is \(T_0(E'^\vee)\) for the reverse near-equal pair.
Howe duality provides its quotient \(E\).

When \(L\) is even, the remaining full lift of \(E'\), already
known to be nonzero, is irreducible by Proposition~\ref{prop:equal}, applied in the
reverse direction. After exchanging the Hermitian and skew-Hermitian
roles as in Section~\ref{sec:corankone}, the signatures are again
opposite: the remaining spaces before the exchange have signatures
\((p-k,q-k)\) and \((q-k,p-k)\). The reverse partner splitting
exponent is \(b\), and a coordinate \(v=u+(b-c)/2\) of
\(E'\) satisfies \(\operatorname{Re}(v-b/2)=\operatorname{Re}(u-c/2)<-(L-1)/2\leqslant0\).
This excludes every prohibited half-integer in
Proposition~\ref{prop:equal}. No unitarizability assumption on the
reverse full lift is needed there. Its irreducible quotient is
\(E\), so the full reverse lift equals \(E\).
The iterated calculations give \(T_0(S)\twoheadrightarrow M_J\)
in both parities, with an isomorphism when \(L\) is even.

The composition \(T_0(S)\twoheadrightarrow M_J\twoheadrightarrow J\) gives a nonzero continuous invariant trilinear form on the Weil representation, \(S\), and \(J^\vee\), by the nondegenerate dual pairing. Taking the \(G_n\)-coinvariant first, using nuclear tensor exactness as in Section~\ref{sec:coinvariant-quotients}, gives a nonzero continuous invariant bilinear form on \(S\) and \(\Theta(J)\). In particular \(\Theta(J)\ne0\). Restricting the pairing to the Harish--Chandra modules gives a nonzero map from that of \(S\) to the restricted dual of that of \(\Theta(J)\), by density and compact equivariance. The Casselman--Wallach equivalence gives a nonzero continuous map \(S\longrightarrow\Theta(J)^\vee\) \cite[Introduction, p.~46; Section~5.2, Lemma~5.3, p.~69]{BernsteinKroetz}.
The preceding algebraic comparison shows that \(\Theta(J)^\vee\) is irreducible, so it is the unique Langlands quotient of \(S\).
This proves \eqref{eq:stable-parameter}.
Finally, apply the right exact functor \(T_0^{H_{n+L},G_n}\)
to the quotient \(S\twoheadrightarrow\Theta(J)^\vee\).
For even \(L\) we have identified \(T_0(S)\) with \(M_J\),
proving the claimed surjection.
\end{proof}

\subsection{Simultaneous descent to the Langlands quotients}
\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
The tensor symplectic space for \(H^+=H\perp D\) is the
orthogonal sum of the tensor spaces for \(H\) and \(D\).
In the \emph{Schr\"odinger model} on Schwartz functions on the direct
sum of maximal isotropic subspaces, the restriction is the
completed tensor product, as in \cite[Section 7.5, (7.4)]{Ichino}.
The splittings agree: they differ at most by determinant characters
on the respective unitary groups, and their compact vacuum weights
agree by \cite[Lemma 7.10]{Ichino}. On \(G\), the weights add
because the signatures and angular exponents add; on \(\operatorname U(H)\)
the weights are unchanged because the partner and its splitting
character are unchanged. Thus this tensor product has factors
the Weil representation for \(G\times\operatorname U(H)\) and
\(\omega_D\). All coefficient spaces are nuclear Fr\'echet. The tensor and commuting-quotient identifications of Section~\ref{sec:coinvariant-quotients} therefore identify the iterated invariant continuous functionals in either order with the joint invariant functionals on the original tensor product.

Put \(\tau=\theta_0(\sigma)\) and let \(R_\sigma\) be the
full reverse lift of \(\tau\) to \(G\) for this same Weil representation.
By stable-range full irreducibility in the forward direction,
taking the \(G\)-coinvariant first and then the
\(\operatorname{U}(H)\)-coinvariant gives an isomorphism
\[
\begin{split}
 &\operatorname{Hom}_{\operatorname{U}(H)}
 \bigl(\theta_1(\pi^\vee)\widehat{\otimes}\tau^\vee,\mathbb C\bigr)\\
 &\hspace{1em}\cong
 \operatorname{Hom}_G
 \bigl(\pi\widehat{\otimes}R_\sigma\widehat{\otimes}
       \omega_D,\mathbb C\bigr).
\end{split}
\]
Here \(R_\sigma\) is the full lift in the reverse direction, not its irreducible quotient. Its irreducible quotient is \(\sigma\)
by Howe duality. Therefore a nonzero Fourier--Jacobi period
on \((\pi,\sigma)\) pulls back to a nonzero element of this
Bessel Hom space. Interchanging the two representations
does the same for the other factor in the statement.

Conversely, suppose both Bessel Hom spaces are nonzero.
By \eqref{eq:reverse-surjection} in Proposition~\ref{prop:stable}, the standard module
\(M_\sigma\) for \(\sigma\) maps onto \(R_\sigma\).
Thus the first Bessel period gives a nonzero functional on
\(\pi\widehat{\otimes}M_\sigma\widehat{\otimes}\omega_D\).
Pulling it back to \(M_\pi\widehat{\otimes}M_\sigma
\widehat{\otimes}\omega_D\), it annihilates the kernel
of \(M_\pi\twoheadrightarrow\pi\) tensored with the
other two factors.
The period in the reverse order annihilates the kernel
of \(M_\sigma\twoheadrightarrow\sigma\) on the same
tensor product. Both pullbacks are nonzero.
Lemma~\ref{lem:labels} makes this space of standard-module
periods at most one-dimensional. Hence the two pullbacks
are scalar multiples of one another. A single nonzero
functional therefore annihilates both kernels and descends
to \(\pi\widehat{\otimes}\sigma\widehat{\otimes}\omega_D\).
Strict tensor exactness identifies each quotient kernel with its completed tensor product with the remaining factors. Surjectivity of the tensor map makes the image of the second kernel the entire second tensor-product kernel after the first quotient. Hence descent is continuous (Section~\ref{sec:standard}).

Each Bessel factor is at most one by \cite[Theorem B, p.~24]{SunZhu}, since the two groups differ by a nondegenerate line (negating both forms gives the same groups and embedding if the line is positive). The forward lifts are irreducible by Proposition~\ref{prop:stable}. Pullback along the two standard-module quotients is injective, so Lemma~\ref{lem:labels} also bounds \(m_D(\pi,\sigma)\) by one. The equivalence just proved between the nonvanishing of \(m_D(\pi,\sigma)\) and that of both Bessel factors therefore gives the asserted product identity.
\end{proof}

\section{Classification of Fourier--Jacobi periods}
\label{sec:classification}

Every member of the associated Langlands packet of an Arthur parameter is unitarizable, as required by the transfer theorem. In dimension zero this is immediate. In positive dimension, the Galois form of the \(L\)-group used in \cite[(1), (3), (30)]{ArancibiaMezo} is obtained from our Weil-group form by the quotient \(W_{\mathbb R}\to\operatorname{Gal}(\mathbb C/\mathbb R)\), with the same action on the dual group. If \(q:W_{\mathbb R}\to\operatorname{Gal}(\mathbb C/\mathbb R)\) is the quotient, the components \((a(w),w)\) and \((a(w),q(w))\) specify the same parameter in the two conventions, since the action on the dual group factors through \(q\). This also holds with the algebraic \(\operatorname{SL}_2\)-factor; the conversion preserves conjugacy and associated Langlands parameters.

Use the pure complete geometric parameters \((S,\tau)\) of \cite[(26)--(29), pp.~978--979]{ArancibiaMezo}: \(S\) is the dual-group orbit corresponding to the Langlands parameter and \(\tau\) is an irreducible representation of the component group of the stabilizer of a point on \(S\). For a member of the associated Langlands packet, \(S\) is the orbit \(S_A\) of the associated parameter. By Theorem 5.4(b)--(c) of that paper (p.~1005), the microlocal multiplicity (the integer used in its packet-membership condition (55)) is \(\dim(\tau\circ i_{S_A})=\dim\tau>0\), where \(i_{S_A}\) is the surjection from the component group of the centralizer of the full Arthur parameter to the stabilizer component group. Thus (55) puts the representation in the Adams--Barbasch--Vogan Arthur packet of its own pure inner form. This does not require identifying \(\tau\) with a particular Whittaker label. By \cite[Theorem 11.1, p.~1024]{ArancibiaMezo} this packet equals the M\oe glin--Renard packet. The Arthur representation in \cite[Section 1, p.~54 and (5-3), p.~71]{MoeglinRenard} is unitary of finite length, so its irreducible smooth constituents are unitarizable.

\subsection{Equal rank}\label{sec:packet-equal}
First consider the multiplicity \(m_D\) for the Weil representation without complex conjugation.
For a positive Hermitian line \(D\), choose \(d\in D\) with
\(q_D(d,d)=1/2\) for the Hermitian form \(q_D\). Then \(w\mapsto w\otimes d\) identifies the real
tensor symplectic form of \cite[Section 2.2]{Ichino} with
\(\operatorname{Re}q_W\), the form used in \cite[Section 2.2]{XueFJ}.
Both use Kudla's splitting indexed by \(\mu\), so \(\omega_D\) is
the unconjugated model in the definition of the period.
Write \(n=\dim A=\dim B\);
we may assume \(n>0\), since both groups are trivial when \(n=0\).
Choose \(L=2a\) even, with \(a\geqslant n\) and \(L>\max\{j:[x,j]\text{ occurs in }A\text{ or }B\}+1\). Then both target signature indices are at least \(n\) for every source signature, so the same gap is in the stable range for all four packets used below.
Fix the sign of the added line to be \(\delta=(-1)^n\), the
sign required for a relevant Bessel pair in dimensions
\(n+L+1,n+L\) when \(L\) is even
\cite[Section 1.3]{FanBessel}. If \(n\) is odd, simultaneously replace the skew form and the Hermitian line by their negatives. The tensor symplectic form and the splitting on the original group are unchanged by the comparison in Section~\ref{sec:corankone}. This reverses the source signatures without changing the Langlands parameters (the groups and inducing representations are the same). No identification of the Whittaker labels under this relabelling is needed: Lemma~\ref{lem:labels} gives them in the original convention.
Either line sign is allowed in Proposition~\ref{prop:stable}.
Choose the splitting characters of Theorem~\ref{thm:transfer} commonly for all four finite packets for \(A,B,A^\vee,B^\vee\). More explicitly, let \(U_*\) be the maximum of the real parts of their Harish--Chandra coordinates, and write the angular exponents of \(\mu\) and \(\chi_H\) as \(m_\mu\) and \(c_H\). Choose \(c_H\equiv n\pmod{2}\) with \(c_H/2>U_*+(L-1)/2\) and \((c_H+m_\mu)/2>U_*+L/2\). This is possible for either sign of \(m_\mu\) and gives exactly the separation inequalities in Proposition~\ref{prop:stable} for gaps \(L,L+1\), respectively. The character \(\chi_W\) may be any fixed splitting character of the required parity. By
Proposition~\ref{prop:stable}, the augmented Arthur parameters
for the first two lifts in that theorem are
\[
 \begin{split}
 X&=A^\vee\otimes\chi_W\chi_{H^+}^{-1}
                 \oplus(\chi_W\boxtimes\operatorname{Sym}^{L}\mathbb C^2),\\
 Y&=B\otimes\chi_W\chi_H^{-1}
                 \oplus(\chi_W\boxtimes\operatorname{Sym}^{L-1}\mathbb C^2).
 \end{split}
\]
The actual Bessel period is between members of the associated
Langlands packets of \(X\) and \(Y^\vee\), whose dimensions
are \(n+L+1\) and \(n+L\). Both are Arthur parameters:
the twisting characters have odd and even angular exponents, respectively, preserving the original good and bad parities in the new dimensions, and the two added
blocks have good parity since \(\chi_W|_{\mathbb R^\times}
=\operatorname{sgn}^n\).
The restriction convention of \cite[Section 1.1]{FanBessel}
therefore tests the pair \((X,Y)\), not \((X,Y^\vee)\).

The codimension-one Bessel analogue of Lemma~\ref{lem:labels} is \cite[Proposition 2.2]{FanBessel}. We verify that the unique contributing pair, whenever it exists, is in the image of the stable lifts from a common source pure form.
We call the lifts with dimension gaps \(L\) and \(L+1\) the even-gap and odd-gap lifts, irrespective of the parity of the target dimension. The even-length block adds no component-group generator, as all its constituents have nonzero exponent. The odd-length block adds exactly the generator indexed by \(\chi_W\), distinct from the twisted original generators by separation. Howe duality and the signature formulas give injective maps across pure forms. By \cite[Section 5.1]{Ichino} and \cite[Section 1.1]{XueFJ}, a packet with \(h\) distinct generators has \(2^h\) members across pure forms. Thus the even-gap lift fills its target packet, and taking contragredients fills the dual packet. In the odd-gap case let \(h\) denote the number of generators of its own source packet.

For the odd-gap lift, Proposition~\ref{prop:stable} places the new exponent-zero character in the signature block of the added line. Separation puts it first in the decreasing list of good-parity coordinates, counted with repetitions. Its label is therefore \(\delta\) by \cite[Section 5.3.1]{Ichino}, regardless of repetitions among the other coordinates. Each old good-parity coordinate changes signature block; its index increases by one for the odd-gap lift and is unchanged for the even-gap lift. Thus the old labels are preserved by the odd-gap lift and negated by the even-gap lift, in the relabelled source convention. For the Hermitian targets of even dimension the Whittaker datum is \(\overline{\psi^{\mathbb C}}\): Ichino's character \(z\mapsto\exp(2\pi i\operatorname{Im}z)\) in \cite[Section 5.2]{Ichino} differs from it by positive real scaling. This agrees with \cite[Proposition 2.2]{FanBessel}, whose root number itself uses \(\psi^{\mathbb C}\). Induction of the other tempered characters and passage to the Langlands quotient preserve the new label \cite[Section 5.3.2]{Ichino}\cite[Section 1.1]{XueFJ}. Exactly \(2^h\) characters of the enlarged component group have value \(\delta\) there. By injectivity these form precisely the image of the odd-gap lift, also when \(h=0\).

The Bessel root-number formula for the added generator of
\(X\), when the Bessel period exists, is
\begin{equation}\label{eq:added-root-number}
 \varepsilon(\chi_W\otimes\phi_{Y^\vee},\psi^{\mathbb C})
 =
 \varepsilon\left(\phi_B^\vee\otimes\chi_H
             \oplus\bigoplus_{j=0}^{L-1}\nu^{(L-1)/2-j},
             \psi^{\mathbb C}\right)
 =(-1)^n.
\end{equation}
For the last equality in \eqref{eq:added-root-number}, put \(\psi_0(z)=\exp(2\pi i\operatorname{Tr}_{\mathbb C/\mathbb R}z)\), so \(\psi^{\mathbb C}(z)=\psi_0(iz)\). For \(m\in\mathbb Z,\ s\in\mathbb C\), Tate's formula at exponent \(s+1/2\) and change of character, with self-dual measure \(2\,d\operatorname{Re}z\,d\operatorname{Im}z\), give
\[
 \varepsilon((z/|z|)^m\nu^s,\psi^{\mathbb C})=i^{|m|+m}=(-1)^{\max(m,0)}.
\]
See \cite[(3.2.3), (3.2.5), p.~13]{TateWeil} and \cite[Section 5]{GGP}; for positive angular exponent use the conjugate complex embedding in (3.2.5). Conjugate-dual pairs have equal angular exponents and opposite radial exponents, hence contribute one. This includes the even-length added block, all pairs of nonzero radial exponent and the bad-parity pairs at exponent zero. Each remaining good-parity character of \(\phi_B^\vee\) has angular exponent congruent to \(n-1\) modulo two; twisting by \(\chi_H\) makes it odd and, by the common separation choice, positive. It contributes \(-1\). The remaining multiplicity (counting repeated characters) is congruent to \(n\) modulo two, since all discarded terms of \(\phi_B^\vee\) occur in pairs. The root number is therefore \(\delta\), so the distinguished Bessel representation belongs to the odd image.

Relevance of the target pair means that the larger target is obtained
by adding a line of sign \(\delta\) to the smaller one. The image
of a source of signature \((p_1,q_1)\) on the odd side has signature
\((q_1+a,p_1+a)\) augmented by that very line, while the image of
a source of signature \((p_2,q_2)\) on the even side has signature
\((q_2+a,p_2+a)\). Dualizing a representation does not change its
underlying form. Subtracting the fixed line and the common hyperbolic
augmentation gives \((p_1,q_1)=(p_2,q_2)\). Thus the preimages
are on the same source pure form.

The same image and relevance assertions hold with the source factors interchanged. On the finite set of relevant ordered source pairs \((\pi,\sigma)\), denote the two Bessel factors in \eqref{eq:transfer-product} by \(b_1,b_2\). The injective lift maps and the image descriptions identify each sum \(\sum b_i\) with its augmented Bessel packet multiplicity: pairs outside the images have zero Bessel period, and a contributing target pair has a unique relevant preimage.

If either sum is zero, the sum of the products is zero. Otherwise each nonzero factor gives, by the reverse-full-lift surjection in the proof of Theorem~\ref{thm:transfer}, a nonzero period on the two source standard modules in the unconjugated model. For \(b_2\) interchange the first two tensor factors to put the functional in the order \((M_\pi,M_\sigma)\); the Weil factor is unchanged. By Lemma~\ref{lem:labels} there is at most one such ordered pair across all pure forms, so the supports of the two nonzero factors are the same singleton. Hence \(\sum b_1b_2=(\sum b_1)(\sum b_2)\), proving the packet transfer identity before using the Bessel matching criterion.

By the codimension-one Bessel nonvanishing criterion \cite[Theorem 1.1]{FanBessel},
the distinguished pair for the first factor exists if and only
if \(C(X,Y)\) holds, with the parity inherited from the
respective dimensions. The original blocks are separated from the two long added blocks.
Since \(L\geqslant4\) exceeds every original length by at least two, the
block of length \(L+1\) must occur in an ordinary pair: it is neither
a block of length one nor eligible for an exceptional group, and the added block
of length \(L\) is its only possible partner. Removing this pair and applying
the common twist \(\chi_{H^+}\chi_W^{-1}\), the condition becomes
\[
 C(A^\vee,B\otimes\mu)
 \quad\Longleftrightarrow\quad C(A,B^\vee\otimes\mu^{-1}).
\]
A common translation of the centers preserves every matching rule.
Negating the centers preserves ordinary adjacency and the first exceptional group,
and sends the second exceptional group with displacement \(\epsilon\) to that with displacement \(-\epsilon\).
Both operations preserve repetitions, equal-center exclusions and the transported parity labels, and are invertible.
For the other Bessel factor the corresponding condition is
\(C(B^\vee,A\otimes\mu)\), which becomes \(C(A,B^\vee\otimes\mu^{-1})\)
by interchange followed by the common twist \(\mu^{-1}\).

Consequently the product is one if this condition holds
and zero otherwise.

Finally, in equal rank the convention of Theorem~\ref{thm:classification}
uses the complex conjugate Weil representation. Since the packet
members are unitarizable, their complex conjugates are their
contragredients. Conjugating the period therefore gives
\[
 m(\pi,\sigma)=m_D(\pi^\vee,\sigma^\vee).
\]
Substituting the dual Arthur parameters in the preceding
criterion yields \(C(A,B^\vee\otimes\mu)\), as stated.
The root-number labels in the stated convention are precisely
those of Lemma~\ref{lem:labels}.

\subsection{Positive even codimension}
Suppose now that \(\dim A-\dim B=2r>0\).
Apply \eqref{eq:codimension-reduction} from Section~\ref{sec:reduce-equal} on the finitely many relevant pairs, including \(B=0\) by the zero-dimensional case established in Section~\ref{sec:standard}. Choose the auxiliary parameters with imaginary parts distinct up to sign from those of all original centers in both \(A\) and \(B\). As proved in Section~\ref{sec:standard}, the enlarged induction of the unitarizable \(\sigma\) is the irreducible Langlands quotient for \(\phi_B\oplus\bigoplus_j(\gamma_j\oplus(\gamma_j^c)^{-1})\).

With \(\mu(z)=(z/|z|)^{1+2k}\), the enlarged Arthur parameter \(B'\) is obtained from \(B\) by adjoining \([k+it_j,1]+[k-it_j,1]\) for each \(j\). Since \(t_j\ne0\), both blocks have bad parity. The packet bijection of Section~\ref{sec:standard} preserves component labels and adds \((r,r)\) to signatures. It is onto: the Langlands classification places all the added non-conjugate-self-dual unitary pairs among the general linear inducing factors, and deleting precisely these pairs recovers the original parameter, labels and signatures \cite[Section 1.1]{XueFJ}. Hence every relevant equal-rank pair arises from a relevant original pair. The added length-one blocks may be left unused. Even after duality and the twist by \(\mu\), their imaginary parts are distinct up to sign from those of all original centers. They have no length-two partner at their center, cannot obstruct an original exceptional match by supplying a length-one block at the same center, and are ineligible for exceptional groups because of their bad parity. Thus
\[
 C(A,(B')^\vee\otimes\mu)
      \ \Longleftrightarrow\ C(A,B^\vee\otimes\mu).
\]
The added pairs do not change the root numbers, by the cancellation in the proof of Lemma~\ref{lem:labels}. The equal-rank classification therefore gives the required multiplicities and labels by \eqref{eq:codimension-reduction}. For \(B=0\) the enlarged packet consists of the single tempered induction from the zero group, on signature \((r,r)\). The original period is a Whittaker functional as in Lemma~\ref{lem:labels}; the criterion is that all blocks of \(A\) have length one, with trivial contributing label. This proves Theorem~\ref{thm:classification}.

\section{Counterexamples to ordinary matching}\label{sec:examples}

Here failure of ordinary matching refers to the comparison of \(A\) with \(B^\vee\otimes\mu\) in Theorem~\ref{thm:classification}.

\begin{corollary}\label{cor:examples}
For \(r\geqslant0\) and \(a\geqslant2\), the quasi-split pair
\[
 \operatorname U(a+r+2,a+r+1)\times
 \operatorname U(a+2,a+1)
\]
has Arthur-type Langlands packets admitting a period.
Both associated Langlands parameters are non-tempered with distinct Harish--Chandra coordinates. The pair fails ordinary matching.
\end{corollary}

\begin{proof}
No result of \cite{FanBessel} is used in the construction. Take \(\mu(z)=z/|z|\), \(H_0=\operatorname U(0,2)\), and \(H_1=\operatorname U(1,2)\), obtained by adding a positive Hermitian line \(D\). Their trivial representations \(\tau,\rho\) have a Bessel period. For \(\rho\) the standard module is \(\nu\rtimes 1\) on \(H_1\) (the half modulus is \(\nu\) and the opposite-exponent induction contains the constants), giving \([0,3]\). The compact trivial \(\tau\) has highest weight zero, giving \([-1/2,1]+[1/2,1]\) by \cite[Section 5.3.1]{Ichino}. Put \(G=\operatorname U(a+2,a+1)\), \(L=2a\), \(\chi_{H_0}=1,\chi_{H_1}=\mu,\chi_G=(z/|z|)^b\), with \(b>2a+1\) odd. Both lifts are in the stable range. Exchange roles as in Section~\ref{sec:corankone}, reversing both signatures. In the original signatures the target is the reversed source plus \(a\) hyperbolic planes, and for \(H_0\) also a negative line. The dimension gaps are \(L,L+1\), the largest original Harish--Chandra coordinates \(1,1/2\); both separation inequalities are \(b>2a+1\). Proposition~\ref{prop:stable} gives irreducible unitarizable lifts \(R,S\) of \(\rho,\tau\). Taking \(G\)- and \(H_0\)-coinvariants in opposite orders, with coefficients \(R^\vee,\tau^\vee\), in the orthogonal-sum Weil model as in Section~\ref{sec:stable}, gives
\[
 \operatorname{Hom}_{H_0}
       (\Theta_{G\to H_1}(R)\widehat\otimes\tau^\vee,\mathbb C)
 \ \cong\
 \operatorname{Hom}_{G}(R^\vee\widehat\otimes S
                                  \widehat\otimes\omega_D,\mathbb C),
\]
whose left side is nonzero by Howe duality, since the full reverse lift of \(R\) surjects onto \(\rho\). Complex conjugation gives a nonzero period on \((R,S^\vee)\). The period space has dimension at most one by \cite[Theorem B, p.~3326 and Section 3.3, p.~3332]{LiuSun}: the tensor of the smooth oscillator with the inflated irreducible representation of the unitary group is an irreducible representation of the Jacobi group with nontrivial Heisenberg central character. Rescaling the Heisenberg center converts their group-law convention to ours and retains nontriviality; the theorem holds for every such central character. Thus \(m(R,S^\vee)=1\), without appealing to Lemma~\ref{lem:labels} or to the Bessel classification.

By Proposition~\ref{prop:stable}, the Langlands parameters of
\(R,S^\vee\) are associated with the respective Arthur parameters
\[
 \begin{split}
 A&=[(1-b)/2,3]+[1/2,L],\\
 B&=[(b-1)/2,1]+[(b+1)/2,1]+[0,L+1].
 \end{split}
\]
For example, \(a=2,b=7\) gives \(A=[-3,3]+[1/2,4]\)
and \(B=[3,1]+[4,1]+[0,5]\). Both associated Langlands parameters are non-tempered.
Their Harish--Chandra coordinates are distinct: the coordinates of the long blocks in \(A\) and \(B\) are the integers in \([1-a,a]\) and \([-a,a]\), respectively. The three coordinates of the remaining block of \(A\) lie strictly below its interval, while the two remaining coordinates of \(B\) lie strictly above its interval.
In \(B^\vee\otimes\mu\), the two blocks of length one have centers
\(1-b/2\) and \(-b/2\); the other block is \([1/2,L+1]\).
The long blocks match by ordinary adjacency; the length-three block of \(A\) has no ordinary partner at its center but matches the two length-one blocks by the first exceptional pattern.

For the following induction identity, let \(D,E\) denote irreducible representations of \(\operatorname U(W)\), and put \(V=W\perp(X\oplus X')\), where \(X,X'\) are dual isotropic lines. In the reference splitting \(\mu(z)=z/|z|\) we have
\begin{equation}\label{eq:rank-one-period}
 m(\nu^s\rtimes D,E)=m(D,E)
\end{equation}
outside countably many proper polynomial zero sets in \(s\). We prove this equality directly; compare the induction inequality in \cite[Theorem 4.4.1]{ChenMultiplicity}.

Let \(N_X\) be the line stabilizer's unipotent radical and \(J=N_X\rtimes\operatorname U(W)\). For dual generators \(e,f\) of \(X,X'\) with \(q_V(e,f)=1\), the elements of \(N_X\) fix \(e\), send \(w\in W\) to \(w-q_W(w,v)e\), and send \(f\) to \(f+v+(t-q_W(v,v)/2)e\) (\(v\in W,t\in\mathbb R\)). The orbits of \(J\) on the space of isotropic lines in \(V\) are the lines not perpendicular to \(X\), on which \(N_X\) acts freely and transitively; the point \(X\); and the remaining lines in \(X^\perp\), when this last set is nonempty. In the last orbit translations remove the \(X\)-coordinate and \(\operatorname U(W)\) is transitive on isotropic lines of \(W\). The normalized induction bundle tensored with \(E\) and the conjugate oscillator is a tempered \(J\)-vector bundle by \cite[Definition 2.14, Section 3.3 and Lemma 3.1]{ChenSun}; this concerns bundle transition maps and the group action, not matrix coefficients. At \(X\) central shears fix the inducing fiber and act trivially on \(X,V/X\), hence on the tangent space and all symmetric powers of its complexified dual (the conormal space). On the oscillator they act by a nontrivial character, so the wedge contraction used in Section~\ref{sec:corankone} applies to all jets.

At an isotropic line \(Y\subset W\), the stabilizer is \(N'\rtimes P_Y\), where \(P_Y\) stabilizes \(Y\) in \(\operatorname U(W)\) and \(N'\subset N_X\) has translations in \(Y^\perp\cap W\). The \(X'\)-coordinate has surjective differential at \(Y\), identifying the normal space with \(\operatorname{Hom}_{\mathbb C}(Y,X')\). The stabilizer acts trivially on \(V/X^\perp\), hence by the inverse line scalar on the normal space. The conormal powers are sums of scalar characters. The translations by \(Y\) are central in \(N'\) by the form equation and normalized by \(P_Y\); they fix \(Y\) and act trivially on \(Y^\perp_V/Y\), hence on the inducing fiber. In the mixed Schr\"odinger model on the dual isotropic line \(Y'\), translation by \(y\in Y\) multiplies by the conjugate central character of the real symplectic pairing with \(x\in Y'\) \cite[(2.6)]{XueFJ}. In dual real bases the infinitesimal actions are two independent coordinate multipliers. Each is injective with image the kernel of restriction by Taylor division near its hyperplane and ordinary division away; a Schwartz cutoff equal to one at zero splits restriction. Thus the relative Lie algebra complex for the abelian translation group \(Y\), the two-multiplier Koszul complex, has homology only in degree zero (evaluation at zero), also with nuclear coefficients. The quotient is equivariant for the stabilizer since \(Y\) is normal in it. In this polarization both the residual Heisenberg operator and quadratic phase of its radical evaluate to the identity at zero \cite[(2.5)--(2.6)]{XueFJ}. The radical also fixes \(Y^\perp_V/Y\) and \(N'/Y\), since it fixes \(Y^\perp_W/Y\) and the center.

Projection modulo the Lie algebra of \(Y\) with evaluation at zero is a chain map. Filter by exterior degree outside this ideal; the Koszul calculation and compact averaging give homology isomorphisms on the graded complexes, hence on the full complexes by the finite filtration. In the quotient for \((N'/Y)\rtimes P_Y\), filter by exterior degree in \(N'/Y\), giving graded relative \(P_Y\)-complexes with these exterior powers in the coefficients. Including the relative modular character from \cite[Theorem 1.12]{ChenSun}, the coefficients other than \(E\) are inflated from the Levi; the line scalar acts by \(\nu^s\) times fixed characters from jets, oscillator, exterior powers and moduli. Shapiro and the tensor identity \cite[Propositions 6.6, 7.4 and Theorem 7.5]{ChenSun} give homology against normalized inductions to \(\operatorname U(W)\) with a holomorphic general linear coordinate \(s+h\), where \(h\) is fixed. The trace-element argument of Section~\ref{sec:standard} with \(d=1\) gives the central annihilator with polynomial \(\prod_i(x_i-s-h)\), regardless of the residual coefficient. Its value on \(E^\vee\) is a nonzero polynomial in \(s\); outside its zeros, the central-action vanishing argument of Section~\ref{sec:standard} and the exterior-degree filtration give zero stabilizer homology. All boundary jets have zero homology, so \cite[Theorems 1.12--1.13, \(i_0=1\)]{ChenSun} gives a topological isomorphism on zeroth homology from the open orbit, hence an isomorphism on periods. In the \href{https://arxiv.org/abs/1901.00730v2}{revised author version} of these theorems, take \(i=1\): the stabilizer homologies in degrees \(0,1,2\) vanish for every boundary jet, in particular the required degree-two homology is finite dimensional. The stabilizer of \(X'\) is \(\operatorname U(W)\), with inducing fiber \(D\) and trivial relative modulus, giving the equal-rank period by Frobenius reciprocity.

For \(r>0\), let \(R_i,T_i\) be the inductions of \(R,S^\vee\) by the first \(i\) \emph{spherical unitary characters} (here characters \(\nu^{it_j}\), \(\nu^{is_j}\) with trivial angular part), respectively. We need one joint choice of the real parameters, not merely separate choices for the successive identities. Order the variables \(t_1,s_1,\ldots,t_r,s_r\). For the rank-one step adding \(t_i\), the Harish--Chandra coordinates of \(T_{i-1}\) depend only on earlier variables, whereas each central-character factor contains \(-it_i\). For the codimension-two step adding \(s_i\) to \(T_{i-1}\), the coordinates of \(R_i\) do not involve \(s_i\), and each excluded factor contains \(-is_i\). All shifts in these factors come from the fixed jet, oscillator and modulus characters, not the radial parameters. Finally, for \eqref{eq:codimension-reduction} applied to \((R_r,S^\vee)\), the target coordinates involve only the \(t_j\), and the excluded factors have a term \(-i\sum_{j\in J}s_j\) with \(J\ne\varnothing\). These are nonzero affine polynomials in the joint variables, so the products of such factors are nonzero as well. Together with the restrictions that the variables be nonzero and have pairwise distinct absolute values, all exclusions lie in a countable union of proper polynomial zero sets in \(\mathbb R^{2r}\), each of which is closed with empty interior. Baire's theorem gives a simultaneous choice. All the inductions are irreducible by Section~\ref{sec:standard}. Identities \eqref{eq:rank-one-period} and \eqref{eq:codimension-reduction} give \(m(R_i,T_i)=m(R_i,T_{i-1})=m(R_{i-1},T_{i-1})\), and then \(m(R_r,S^\vee)=m(R_r,T_r)=1\). The new Arthur parameter is \(A+\sum_{j=1}^r([\sqrt{-1}t_j,1]+[-\sqrt{-1}t_j,1])\).
The new blocks cannot supply a length-two or length-four block at the center of the length-three block that obstructs ordinary matching. Their nonreal Harish--Chandra coordinates are pairwise distinct and disjoint from the old real coordinates, preserving regularity. Both signatures are quasi-split since their positive and negative indices differ by one.
For a different splitting character
\(\mu'=\mu(z/|z|)^{2k}\), twist the smaller representation by
\(\det^k\). The conjugate Weil representation acquires the inverse
determinant twist, and the comparison parameter
\(B^\vee\otimes\mu\) is unchanged. The twist translates all Harish--Chandra coordinates of the smaller representation by the same real number \(k\), so regularity and the nonzero radial exponents are also preserved.
\end{proof}

\begingroup
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\endgroup


\begin{thebibliography}{AvLTV20}
\raggedright
\interlinepenalty=10000

\bibitem[AG08]{AizenbudGourevitch}
A.~Aizenbud and D.~Gourevitch, \emph{{Schwartz functions on Nash manifolds}},
  Int. Math. Res. Not. (2008), rnm155,
  \url{https://doi.org/10.1093/imrn/rnm155}.

\bibitem[ARM25]{ArancibiaMezo}
Nicolas Arancibia~Robert and Paul Mezo, \emph{{Equivalent definitions of Arthur
  packets for real unitary groups}}, Represent. Theory \textbf{29} (2025),
  968--1027, \url{https://doi.org/10.1090/ert/707}.

\bibitem[Ato20]{Atobe}
H.~Atobe, \emph{{On the non-vanishing of theta liftings of tempered
  representations of \(\operatorname U(p,q)\)}}, Adv. Math. \textbf{363}
  (2020), 106984, \url{https://doi.org/10.1016/j.aim.2020.106984}.

\bibitem[AvLTV20]{AdamsVogan}
J.~D. Adams, M.~van Leeuwen, P.~E. Trapa, and D.~A. Vogan, Jr., \emph{{Unitary
  representations of real reductive groups}}, Ast\'erisque, vol. 417,
  Soci\'et\'e Math\'ematique de France, 2020,
  \url{https://doi.org/10.24033/ast.1119}.

\bibitem[BK14]{BernsteinKroetz}
J.~Bernstein and B.~Kr{\"o}tz, \emph{{Smooth Fr\'echet globalizations of
  Harish--Chandra modules}}, Israel J. Math. \textbf{199} (2014), 45--111,
  \url{https://doi.org/10.1007/s11856-013-0056-1}.

\bibitem[BP20]{BeuzartPlessis}
R.~Beuzart-Plessis, \emph{{A local trace formula for the Gan--Gross--Prasad
  conjecture for unitary groups: the Archimedean case}}, Ast\'erisque, vol.
  418, Soci\'et\'e Math\'ematique de France, 2020,
  \url{https://doi.org/10.24033/ast.1120}.

\bibitem[Cas89]{CasselmanGlobalization}
W.~Casselman, \emph{{Canonical extensions of Harish-Chandra modules to
  representations of \(G\)}}, Canad. J. Math. \textbf{41} (1989), 385--438,
  \url{https://doi.org/10.4153/CJM-1989-019-5}.

\bibitem[CCW26]{CCW}
R.~Chen, J.~Q. Chong, and C.~Wang, \emph{{Non-tempered Gan--Gross--Prasad
  conjecture for classical groups: the Bessel case}}, 2026, Preprint,
  \url{https://arxiv.org/abs/2611.20494v1}.

\bibitem[CCZ26]{ChenChenZou}
C.~Chen, R.~Chen, and J.~Zou, \emph{{Fourier--Jacobi models for real
  symplectic-metaplectic groups: the basic case}}, 2026, Preprint,
  \url{https://arxiv.org/abs/2601.09062v1}.

\bibitem[Che23]{ChenMultiplicity}
C.~Chen, \emph{{Multiplicity formula for induced representations: Bessel and
  Fourier--Jacobi models over Archimedean local fields}}, 2023, Preprint,
  \url{https://arxiv.org/abs/2308.02912v1}.

\bibitem[CHM00]{CasselmanHechtMilicic}
W.~Casselman, H.~Hecht, and D.~Mili\v{c}i\'c, \emph{{Bruhat filtrations and
  Whittaker vectors for real groups}}, Representation theory of real and p-adic
  groups, Proc. Sympos. Pure Math., vol.~68, Amer. Math. Soc., 2000,
  \url{https://doi.org/10.1090/pspum/068/1767896}, pp.~151--190.

\bibitem[CS21]{ChenSun}
Y.~Chen and B.~Sun, \emph{{Schwartz homologies of representations of almost
  linear Nash groups}}, J. Funct. Anal. \textbf{280} (2021), 108817,
  \url{https://doi.org/10.1016/j.jfa.2020.108817}.

\bibitem[Fan26]{FanBessel}
X.~Fan, \emph{{Bessel periods and the non-tempered Gan--Gross--Prasad
  conjecture for real unitary groups}}, 2026, Preprint,
  \url{https://hexagonmath.org/2612.12219v1}.

\bibitem[GGP12]{GGP}
W.~T. Gan, B.~H. Gross, and D.~Prasad, \emph{{Symplectic local root numbers,
  central critical \(L\)-values, and restriction problems in the representation
  theory of classical groups}}, Ast\'erisque \textbf{346} (2012), 1--109,
  \url{https://doi.org/10.24033/ast.912}.

\bibitem[GGP20]{GGP20}
\bysame, \emph{{Branching laws for classical groups: the non-tempered case}},
  Compos. Math. \textbf{156} (2020), 2298--2367,
  \url{https://doi.org/10.1112/S0010437X20007496}.

\bibitem[GI16]{GanIchino}
W.~T. Gan and A.~Ichino, \emph{{The Gross--Prasad conjecture and local theta
  correspondence}}, Invent. Math. \textbf{206} (2016), 705--799,
  \url{https://doi.org/10.1007/s00222-016-0662-8}.

\bibitem[Gou17]{Gourevitch}
D.~Gourevitch, \emph{{Composition series for degenerate principal series of
  \(\operatorname{GL}(n)\)}}, C. R. Math. Rep. Acad. Sci. Canada \textbf{39}
  (2017), 1--12,
  \url{https://mathreports.ca/article/composition-series-for-degenerate-principal-series-of-gln/}.

\bibitem[GW26]{GengWu}
Z.~Geng and K.~Wu, \emph{{Archimedean homological theta lifting for Type II dual
  pairs}}, 2026, Preprint, \url{https://arxiv.org/abs/2612.50489v1}.

\bibitem[GX26]{GengXue}
Z.~Geng and H.~Xue, \emph{{Casselman--Wallach property for homological theta
  lifting}}, 2026, Preprint, \url{https://arxiv.org/abs/2601.14832v2}.

\bibitem[Haa17]{Haan}
J.~Haan, \emph{{On the Fourier--Jacobi model for some endoscopic Arthur packet
  of \(\operatorname U(3)\times\operatorname U(3)\): the nongeneric case}},
  Pacific J. Math. \textbf{286} (2017), 69--89,
  \url{https://doi.org/10.2140/pjm.2017.286.69}.

\bibitem[How89]{HoweTranscending}
R.~Howe, \emph{{Transcending classical invariant theory}}, J. Amer. Math. Soc.
  \textbf{2} (1989), 535--552, \url{https://doi.org/10.2307/1990942}.

\bibitem[Ich22]{Ichino}
A.~Ichino, \emph{{Theta lifting for tempered representations of real unitary
  groups}}, Adv. Math. \textbf{398} (2022), 108188,
  \url{https://doi.org/10.1016/j.aim.2022.108188}.

\bibitem[Kna23]{KnappLie}
A.~W. Knapp, \emph{Lie groups beyond an introduction}, digital second ed.,
  Published by the Author, East Setauket, NY, 2023,
  \url{https://www.math.stonybrook.edu/~aknapp/download/Beyond2-clickable.pdf}.

\bibitem[LM15]{LokeMa}
H.~Y. Loke and J.~Ma, \emph{{Invariants and \(K\)-spectrums of local theta
  lifts}}, Compos. Math. \textbf{151} (2015), 179--206,
  \url{https://doi.org/10.1112/S0010437X14007520}.

\bibitem[LS13]{LiuSun}
Y.~Liu and B.~Sun, \emph{{Uniqueness of Fourier--Jacobi models: the Archimedean
  case}}, J. Funct. Anal. \textbf{265} (2013), 3325--3344,
  \url{https://doi.org/10.1016/j.jfa.2013.08.034}.

\bibitem[MR19]{MoeglinRenard}
C.~M{\oe}glin and D.~Renard, \emph{{Sur les paquets d'Arthur des groupes
  unitaires et quelques cons\'equences pour les groupes classiques}}, Pacific
  J. Math. \textbf{299} (2019), 53--88,
  \url{https://doi.org/10.2140/pjm.2019.299.53}.

\bibitem[Pau98]{PaulI}
A.~Paul, \emph{{Howe correspondence for real unitary groups}}, J. Funct. Anal.
  \textbf{159} (1998), 384--431, \url{https://doi.org/10.1006/jfan.1998.3330}.

\bibitem[Pau00]{PaulII}
\bysame, \emph{{Howe correspondence for real unitary groups II}}, Proc. Amer.
  Math. Soc. \textbf{128} (2000), 3129--3136,
  \url{https://doi.org/10.1090/S0002-9939-00-05359-4}.

\bibitem[Prz96]{PrzebindaIC}
Tomasz Przebinda, \emph{{The duality correspondence of infinitesimal
  characters}}, Colloq. Math. \textbf{70} (1996), 93--102,
  \url{https://doi.org/10.4064/cm-70-1-93-102}.

\bibitem[SZ12]{SunZhu}
B.~Sun and C.-B. Zhu, \emph{{Multiplicity one theorems: the Archimedean case}},
  Ann. of Math. \textbf{175} (2012), 23--44,
  \url{https://doi.org/10.4007/annals.2012.175.1.2}.

\bibitem[Tat79]{TateWeil}
John Tate, \emph{Number theoretic background}, Automorphic Forms,
  Representations, and $L$-Functions, vol.~33, Proc. Sympos. Pure Math., no.~2,
  American Mathematical Society, 1979, pp.~3--26,
  \url{https://doi.org/10.1090/pspum/033.2/546607}.

\bibitem[Tr{\`e}67]{Treves}
Fran{\c{c}}ois Tr{\`e}ves, \emph{Topological vector spaces, distributions and
  kernels}, Pure and Applied Mathematics, vol.~25, Academic Press, New York,
  1967,
  \url{https://shop.elsevier.com/books/topological-vector-spaces-distributions-and-kernels/treves/978-0-12-699450-6}.

\bibitem[Ume08]{UmedaCapelli}
T.~Umeda, \emph{{On the proof of the Capelli identities}}, Funkcial. Ekvac.
  \textbf{51} (2008), 1--15, \url{https://doi.org/10.1619/fesi.51.1}.

\bibitem[Xue24]{XueFJ}
H.~Xue, \emph{{Fourier--Jacobi models for real unitary groups}}, J. Funct.
  Anal. \textbf{287} (2024), 110645,
  \url{https://doi.org/10.1016/j.jfa.2024.110645}.

\bibitem[Xue26]{XueBessel}
\bysame, \emph{{Bessel models for unitary groups and Schwartz homology}}, Amer.
  J. Math. \textbf{148} (2026), 1103--1150,
  \url{https://doi.org/10.1353/ajm.2026.a997141}; locators refer to the
  accepted manuscript dated May 13, 2025:
  \url{https://preprint.press.jhu.edu/ajm/sites/default/files/AJM-h-xue.pdf}.

\bibitem[Yang26]{YangWavefront}
J.~Yang, \emph{{Generalized Whittaker models and wavefront cycles of
  homological theta lifts}}, 2026, Preprint,
  \url{https://hexagonmath.org/2612.12498v1}.

\end{thebibliography}
\end{document}